\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in,top=0.93in,bottom=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array}
\usepackage{placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor,hyperref,bookmark}
\definecolor{navy}{RGB}{26,62,85}
\hypersetup{colorlinks=true,allcolors=navy,pdfauthor={Santiago Pineda Montoya},pdftitle={Residual indices of fixed multiplicative subgroups over number fields: power savings and moment obstructions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}\newcommand{\N}{\mathbb N}\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}\newcommand{\C}{\mathbb C}
\newcommand{\p}{\mathfrak p}\newcommand{\Pp}{\mathfrak P}
\newcommand{\OK}{\mathcal O_K}\newcommand{\Nm}{\mathrm N}
\newcommand{\Gal}{\operatorname{Gal}}\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\Li}{\operatorname{Li}}
\newcommand{\ind}{\mathbf1}\newcommand{\dd}{\delta_*}
\newcommand{\eps}{\varepsilon}
\title{\bfseries Residual indices of fixed multiplicative subgroups over number fields: power savings and moment obstructions}
\author{Santiago Pineda Montoya\\[4pt]
\small Departamento de Matemáticas, Facultad de Ciencias\\[-1pt]
\small Universidad Nacional de Colombia, Medellín 050034, Colombia\\[2pt]
\small\href{mailto:sapinedamo@unal.edu.co}{\texttt{sapinedamo@unal.edu.co}}\quad
\href{https://orcid.org/0000-0001-5736-6634}{\textsc{orcid} 0000-0001-5736-6634}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The residual index of a multiplicative group at a good prime ideal is the index of its reduction in the multiplicative residue group. For a fixed finitely generated group of rank \(r\) over a number field, we prove a power-saving estimate for the full index distribution up to norm \(X\), with errors weighted by \(t^\sigma\), where \(t\) is the index. The estimate is uniform in a Frobenius restriction in a fixed finite Galois extension and allows torsion. Under the generalized Riemann hypothesis it holds for \(r\ge2\) and \(0\le\sigma<(r-1)/(r+2)\). More generally, it follows from a common bound below \(r/(r+1)\) for the real parts of the nontrivial zeta zeros of the relevant division-field composita. Model moments are finite unconditionally for positive orders below \(r\), and empirical moments converge in the proved weight range.

We also give unconditional counterexamples to Ambrose's number-field generalization of Wagstaff's moment heuristic for fixed groups, using the unrestricted count over all residue degrees. For rational generators of rank \(r>1\) in a nontrivial finite Galois extension of \(\Q\), the contribution of each occurring residue degree \(f>1\) contradicts the proposed scales at moment orders \(1<s<1+f(r-1)\). Higher-degree ideals have relative density zero, but their normalized first-moment tails carry a positive contribution, which diverges in rank one. Two rank-three groups over \(\Q(i)\), including a group of norm one that generates the field, have second-moment sums at least of order \(X^{3/2}/\log X\). For \(\langle2,3,5\rangle\), the lower-bound coefficient is \(655\zeta(3)/(14\pi^4)\), where \(\zeta\) is the Riemann zeta function.
\end{abstract}
\section{Introduction}\label{sec:intro}
Artin's primitive root problem, formulated in his correspondence with Hasse
\cite[§17.2]{ArtinHasse2008}, asks how often a fixed rational number
generates the full multiplicative group modulo a prime. For
\(a\in\Q^\times\) and a prime \(p\) dividing neither its numerator nor its
denominator, let \(\ord_p(a)\) denote its multiplicative order modulo \(p\).
The residual index of \(\langle a\rangle\) at \(p\) is
\[
 I_p^{\Q}(a):=\frac{p-1}{\ord_p(a)}.
\]
Artin's problem concerns the primes for which \(I_p^{\Q}(a)=1\).

Even if the density of primes with \(I_p^\Q(a)=t\) exists for every
fixed integer \(t\ge1\), a positive moment also depends on the weight carried by large
indices. This distinction occurs for fixed groups over \(\Q(i)\). In the
examples below, the prime ideals of residue degree two have relative density
zero, yet they contribute a positive amount to the normalized first moment
above every fixed index cutoff.

\begin{samepage}
We prove a conditional power-saving theorem for weighted residual-index
distributions of fixed finitely generated multiplicative subgroups over
number fields. Section~\ref{sec:obstruction} establishes unconditional
higher-degree moment bounds, classwise refinements and explicit
Gaussian coefficients. Section~\ref{sec:range} deduces the admissible
ranks and weights and separates the method's ceiling from the
arithmetic obstruction at weight one.
\par
\end{samepage}

\subsection{The fixed-group moment problem}\label{sec:intro-moments}
Let \(K\) be a number field with ring of integers \(\OK\), and fix a
finitely generated multiplicative subgroup \(\Gamma\le K^\times\).
Its torsion subgroup is denoted by \(\Gamma_{\rm tor}\), and its free
rank \(r\ge1\) is given by \(\Gamma/\Gamma_{\rm tor}\simeq\Z^r\).
Choose a generating tuple of length \(m_\Gamma\), so that
\(\Gamma=\langle\gamma_1,\ldots,\gamma_{m_\Gamma}\rangle\).

For a nonzero prime ideal \(\p\) above a rational prime \(p\), let
\(k_\p=\OK/\p\) be its residue field and \(q_\p=|k_\p|\) its absolute
norm. Its absolute residue degree is \(\deg(\p)=[k_\p:\F_p]\), where
\(\F_p=\Z/p\Z\). Thus \(q_\p=p^{\deg(\p)}\). We call \(\p\) a
higher-degree prime if \(\deg(\p)>1\).

For \(a\in K^\times\), write \(v_\p(a)\) for the normalized additive
valuation, the exponent of \(\p\) in the principal fractional ideal
\(a\OK\). The finite set of primes of bad reduction for \(\Gamma\) is
\[
 S_\Gamma=\bigcup_{j=1}^{m_\Gamma}\{\p:v_\p(\gamma_j)\ne0\}.
\]
A prime \(\p\) is good if \(\p\notin S_\Gamma\), or equivalently if the
whole group \(\Gamma\) lies in the unit group of the local ring
\(\mathcal O_{K,\p}\), the localization of \(\OK\) at \(\p\).
At such a prime the reduction map
\(\operatorname{red}_\p:\mathcal O_{K,\p}^{\times}\to k_\p^\times\)
sends \(a/b\) to \(\bar a\,\bar b^{-1}\) for \(a,b\in\OK\setminus\p\),
where the bars denote residue classes modulo \(\p\) \cite[Chs.~3--4]{MilneANT}. The reduced subgroup is
\[
 \Gamma_\p=\operatorname{red}_\p(\Gamma)
   =\big\langle\operatorname{red}_\p(\gamma_j):1\le j\le m_\Gamma\big\rangle
   \ \le\ k_\p^\times.
\]
Its residual index is
\begin{equation}
 I_{\p}=[k_{\p}^{\times}:\Gamma_{\p}]=\frac{q_{\p}-1}{|\Gamma_{\p}|}.
 \label{eq:index}
\end{equation}

For \(\Gamma\le\Q^\times\) and a good rational prime \(p\), denote
reduction modulo \(p\) by \(\operatorname{red}_p\) and write
\(I_p^\Q=[\F_p^\times:\operatorname{red}_p(\Gamma)]\).
For \(\Gamma=\langle a\rangle\) this recovers \(I_p^\Q(a)\).

For a real norm bound \(X\ge2\), let \(\pi_K(X)\) count all nonzero
prime ideals of \(K\) with \(q_\p\le X\), including every residue
degree, and write \(\pi(X)=\pi_\Q(X)\). For \(\pi_K(X)>0\) and an
integer \(t\ge1\), define
\[
 P_X(t)=\frac{\#\{\p\notin S_\Gamma:q_\p\le X,\ I_\p=t\}}{\pi_K(X)}.
\]
This is the proportion of all prime ideals up to norm \(X\) that
are good and have residual index \(t\). These frequencies are the
masses of the empirical measure \(P_X\).

For real \(s>0\), put
\[
 S_s(X)=\sum_{\substack{\p\notin S_\Gamma\\q_\p\le X}} I_\p^s,
 \qquad
 \frac{S_s(X)}{\pi_K(X)}=\sum_{t\ge1}t^sP_X(t).
\]
The normalized sum \(S_s(X)/\pi_K(X)\) is the \(s\)-th moment of
\(P_X\). To recover its limit from the fixed-index frequencies,
split at a fixed cutoff \(T\ge1\) on the index,
\[
 \frac{S_s(X)}{\pi_K(X)}
 =\sum_{t\le T}t^sP_X(t)+\sum_{t>T}t^sP_X(t).
\]
Suppose that \(P_X(t)\) converges for every fixed \(t\) and that the
limiting frequencies have finite \(s\)-th moment. For each fixed
\(T\), the first sum then converges term by term. Convergence of the
full normalized moment to the moment of the limiting frequencies
is equivalent to the tail condition
\[
 \lim_{T\to\infty}\limsup_{X\to\infty}\sum_{t>T}t^sP_X(t)=0.
\]

We ask for which exponents the tail condition holds and how fast the
moment converges. Theorem~\ref{thm:law} gives a rate for the weighted
index distribution under a common bound on zeta zeros, and
Corollary~\ref{cor:mom} deduces a range of convergent moments.
Theorem~\ref{thm:obstruction} treats the obstruction at weight one
unconditionally.

\subsection{The distribution theorem}
We may restrict the primes by their splitting behavior in a fixed
finite Galois extension \(F/K\) with group \(G_F=\Gal(F/K)\).
Let \(\mathfrak d_{F/K}\) be the relative discriminant ideal. A prime
ideal \(\p\) is \emph{admissible} if it is good for \(\Gamma\) and
unramified in \(F/K\), equivalently if it lies outside
\(S_{\rm exc}=S_\Gamma\cup\{\p:\p\mid\mathfrak d_{F/K}\}\).
Choose a prime ideal \(\Pp\) of the ring of
integers \(\mathcal O_F\) above an admissible
\(\p\), so \(\Pp\cap\OK=\p\). The stabilizer of \(\Pp\) in \(G_F\)
is its decomposition group. The arithmetic Frobenius at \(\Pp\) is
the unique element of this group inducing \(x\mapsto
x^{q_\p}\) on \(k_\Pp=\mathcal O_F/\Pp\). Its order is
\([k_\Pp:k_\p]\), and its conjugacy class \(\Frob_{\p,F/K}\) is
independent of \(\Pp\) \cite[Ch.~8, pp.~139--143]{MilneANT}.
The identity class selects the primes that split completely. For
\(F/K=\Q(i)/\Q\), the identity and complex conjugation select
\(p\equiv1\pmod4\) and \(p\equiv3\pmod4\), respectively.

Let \(C\) be a union of conjugacy classes in \(G_F\), the
\emph{Frobenius filter}. Let \(\mathcal P_C(X)\) be the
admissible primes with \(q_\p\le X\) and \(\Frob_{\p,F/K}\subseteq C\).
For \(\pi_K(X)>0\), the filtered empirical measure \(P_{X,C}\) has
mass at an integer \(t\ge1\) equal to the proportion of all prime ideals
counted by \(\pi_K(X)\) that belong to \(\mathcal P_C(X)\) and have
residual index \(t\). The corresponding frequencies and unnormalized moment sums are
\[
 P_{X,C}(t)=\frac{\#\{\p\in\mathcal P_C(X): I_\p=t\}}{\pi_K(X)},
 \qquad S_{s,C}(X)=\sum_{\p\in\mathcal P_C(X)} I_\p^s .
\]
With this normalization, Chebotarev's theorem gives
\(\sum_{t\ge1}P_{X,C}(t)=|\mathcal P_C(X)|/\pi_K(X)\to |C|/|G_F|\)
\cite[Theorem~8.31]{MilneANT}. Taking \(F=K\) and \(C=\{1\}\)
recovers \(P_X(t)\) and \(S_s(X)\). The moment decomposition and
tail criterion of Section~\ref{sec:intro-moments} apply to
\(P_{X,C}\) and \(S_{s,C}\) under the same hypotheses.

Write \(\Li(X)=\int_2^X dt/\log t\). Motivated by Wagstaff's work
on Fermat pseudoprimes \cite{Wagstaff1982}, Ambrose proposed a
heuristic for these moments \cite[\S4.2, p.~27, (4.2)]{AmbroseThesis2014}.
In our notation, its literal prime-ideal formulation predicts, for a
fixed group and nonempty \(C\), positive constants \(\mathcal A_j\)
depending on the fixed data and on \(s\), with
\begin{equation}
 S_{s,C}(X)\ \sim\
 \begin{cases}
 \mathcal A_1\Li(X),&0<s<r,\\
 \mathcal A_2X,&s=r,\\
 \mathcal A_3\Li(X^{s-r+1}),&s>r .
 \end{cases}
 \label{eq:ambrose}
\end{equation}
Ambrose's results on averages over generating tuples establish
asymptotic formulae and growth bounds
\cite[Theorems~6.1--6.2]{AmbroseThesis2014}.
For the fixed groups considered here, we establish the first line of
\eqref{eq:ambrose} in a conditional range of small positive exponents,
with a power-saving error and an explicit leading constant. We also
exhibit two fixed groups for which that line fails at a larger exponent.

To construct the model for exact indices, first fix an integer
\(n\ge1\) and count the primes at which \(n\mid I_\p\). In a fixed
algebraic closure of \(K\), let \(\mu_n\) denote the group of \(n\)-th
roots of unity and \(\Gamma^{1/n}\) the set of \(n\)-th roots of
elements of \(\Gamma\). The division field \(K_n=K(\mu_n,\Gamma^{1/n})\)
and its compositum \(E_n=FK_n\) are finite Galois over \(K\)
\cite[Chs.~3 and 5]{MilneFT}. At an admissible prime \(\p\) of residue
characteristic coprime to \(n\), the condition \(n\mid I_\p\) is
equivalent to complete splitting in \(K_n/K\) (Section~\ref{sec:model}).
Chebotarev therefore gives the density \(b_C(n)\) of admissible primes
satisfying the filter and \(n\mid I_\p\) at this fixed level.
Write \(k_n=[K_n:K]\) and \(H_n=\Gal(E_n/K_n)\). Let \(B_n\)
be the set of automorphisms of \(E_n\) that fix \(K_n\) and whose
restriction to \(F\) belongs to \(C\). With \(\mu\) denoting the
Möbius function \cite[Ch.~2]{Apostol1976}, put
\begin{equation}
 B_n=\{h\in H_n:h|_F\in C\},\qquad
 b_C(n)=\frac{|B_n|}{[E_n:K]},\qquad
 D_C(t)=\sum_{v\ge1}\mu(v)b_C(tv).
 \label{eq:coeff}
\end{equation}
The last sum applies Möbius inversion to pass from divisibility by
\(n\) to the model mass at the exact index \(t\). The notation \(B_n\)
suppresses the fixed filter. Section~\ref{sec:model} proves absolute
convergence and shows that \(D_C\) is a nonnegative measure on
\(\N\) of mass \(|C|/|G_F|\). For such a measure
\(\nu\) we write \(\nu(t)=\nu(\{t\})\).

For a number field \(L\), write \(\zeta_L\) for its Dedekind zeta function
and \(\zeta=\zeta_\Q\). For \(1/2\le\theta<1\), let \(\mathcal Z(\theta)\)
mean that every nontrivial zero \(z\) of every \(\zeta_{E_n}\) satisfies
\(\Re z\le\theta\). Here nontrivial means \(0<\Re z<1\)
\cite[Ch.~VI, \S1 and Ch.~VIII, \S10]{MilneCFT}. For the completed
function see \cite[\S5, (5.5)--(5.8)]{LagariasOdlyzko1977}.
The generalized Riemann hypothesis (GRH) for this family places all
these zeros on \(\Re z=1/2\) and gives \(\mathcal Z(1/2)\).

In the following estimate \(\sigma\) is the exponent of the weight
\(t^\sigma\). The proof uses \(X^u\) as a cutoff on divisibility levels.
The exponent \(\dd\) measures the unweighted power saving, up to the
arbitrarily small loss \(\eps\), and \(\sigma_*\) is the upper endpoint
of the range of weights.

\begin{theorem}[Weighted distribution]\label{thm:law}
Suppose \(\mathcal Z(\theta)\) holds with \(1/2\le\theta<r/(r+1)\). Define
\begin{equation}
 u=\frac{r+1-r\theta}{2r+1},\qquad
 \dd=\frac{r-(r+1)\theta}{2r+1},\qquad
 \sigma_*=\frac{\dd}{u}.
 \label{eq:parameters}
\end{equation}
For \(0\le\sigma<\sigma_*\) and \(\eps>0\), uniformly over the unions \(C\) in \(G_F\),
\begin{equation}
 \sum_{t\ge1} t^\sigma\big|P_{X,C}(t)-D_C(t)\big|
 \ll_{K,F,\Gamma,\theta,\sigma,\eps}
 X^{-\dd+u\sigma+\eps}\qquad(X\to\infty).
 \label{eq:law}
\end{equation}
\end{theorem}
Theorem~\ref{thm:law} provides the control of large indices required
in Section~\ref{sec:intro-moments}. For \(0<s<\sigma_*\), its
estimate, together with the finiteness of the model moment in
Corollary~\ref{cor:mom}, implies the tail condition for \(P_{X,C}\).
Section~\ref{sec:rank-threshold} gives the exact least admissible
rank for a prescribed zero bound and weight.

The weighted total variation norm in \eqref{eq:law} is the full sum of
absolute discrepancies. It equals the supremum of
\(\big|\sum_t w(t)(P_{X,C}(t)-D_C(t))\big|\) over \(|w(t)|\le t^\sigma\),
even if \(w\) depends on \(X\). At \(\sigma=0\) this bounds the discrepancy
on every set of indices. The hypotheses force \(r\ge2\) and \(\dd>0\),
so the estimate saves a power of \(X\) whenever \(\sigma<\sigma_*\).
Taking \(w(t)=t^s\) gives the moment estimate below.
By the prime ideal theorem, \(\pi_K(X)\sim\Li(X)\).

\begin{corollary}[Positive moments of a fixed group]\label{cor:mom}
For \(s>0\) let \(J_s\) be the generalized Jordan totient
\[
 J_s(n)=n^s\prod_{\ell\mid n}(1-\ell^{-s}),
\]
where \(\ell\) runs over the distinct prime divisors of \(n\) and the empty product equals one. For \(0<s<r\) the series \(M_{s,C}=\sum_{n\ge1}J_s(n)b_C(n)\) converges, and unconditionally
\begin{equation}
 M_{s,C}=\sum_{t\ge1}t^sD_C(t),\qquad M_{s,C}\ge |C|/|G_F|. \label{eq:momentconstant}
\end{equation}
Under the hypotheses of Theorem~\ref{thm:law}, for \(0<s<\sigma_*\) one has
uniformly in \(C\)
\begin{equation}
 S_{s,C}(X)=M_{s,C}\Li(X)
   +O_{K,F,\Gamma,\theta,s,\eps}\big(X^{1-\dd+us+\eps}\big)
    \qquad(\eps>0).\label{eq:mom}
\end{equation}
Under GRH this includes every \(0<s<(r-1)/(r+2)\).
\end{corollary}
Corollary~\ref{cor:mom} answers the moment question in
Section~\ref{sec:intro-moments}. Under the hypotheses of
Theorem~\ref{thm:law}, the normalized moments
\(S_{s,C}(X)/\pi_K(X)\) converge to the explicit constant \(M_{s,C}\)
for \(0<s<\sigma_*\), with the power-saving rate furnished by
\eqref{eq:law}. Unconditionally, the model moments are finite for
\(0<s<r\). For nonempty \(C\), the first line of \eqref{eq:ambrose}
holds in the range of empirical convergence with
\(\mathcal A_1=M_{s,C}\).

The generalized Jordan totient enters through the divisor identity \(\sum_{d\mid n}J_s(d)=n^s\), proved for real \(s>0\) in \eqref{eq:law-jordan}.

The examples below concern larger positive
moments of fixed groups whose reductions satisfy the same algebraic
constraint at every prime of a given splitting type.

\subsection{Why higher-degree primes affect the mean}
Consider \(\Gamma=\langle 2,3,5\rangle\) in \(K=\Q(i)\).
A good prime \(p\equiv3\pmod4\) is inert, so \((p)=p\Z[i]\) is a single
prime ideal of norm \(p^2\). The three rational generators still reduce
into \(\F_p^\times\), while the ambient group now has order \(p^2-1\).
Consequently
\[
 I_{(p)}=\frac{p^2-1}{p-1}\,I_p^\Q=(p+1)I_p^\Q\ge p+1.
\]
Up to norm \(X\), the inert ideals come from rational primes
\(p\le\sqrt X\), so they have relative density zero. In the interval
\(\sqrt X/2<p\le\sqrt X\), however, there are
\(\asymp\sqrt X/\log X\) inert primes by the prime number theorem for
arithmetic progressions. Each has index at least \(\sqrt X/2\).
Their contribution to the first-moment sum is therefore
\(\gg X/\log X\). Since \(\pi_K(X)\sim X/\log X\), this gives a positive
lower bound for their normalized contribution. For every fixed
\(T\) all these indices exceed \(T\) once \(X\) is sufficiently large
(see \eqref{eq:obstruction-block}).

More generally, let \(K/\Q\) be finite Galois with group \(G\) of
order \(d\), and suppose that \(\Gamma\) has rational generators.
For a good unramified rational prime \(p\) with Frobenius class \(U\),
let \(f_U\) be the common order of the elements of \(U\). Then
\(\deg(\p)=f_U\) for every \(\p\mid p\). Since \(\Gamma_\p\subseteq\F_p^\times\), its index is
\(I_\p=((p^{f_U}-1)/(p-1))I_p^\Q\).
To retain the rational factor, let \(b_U^\Q(n)\) be the density among
all rational primes of those with Frobenius class \(U\) and
\(n\mid I_p^\Q\), as in \eqref{eq:coeff} with base \(\Q\) and
auxiliary extension \(K\). With \(\varphi\) denoting Euler's totient,
sum over the nonidentity conjugacy classes to define
\[
 c_K^\sharp(\Gamma)=\sum_{U\ne\{1\}}\frac{d}{f_U}
                   \sum_{n\ge1}\varphi(n)b_U^{\Q}(n),
 \qquad c_K=\sum_{U\ne\{1\}}\frac{|U|}{f_U}.
\]

The series defining \(c_K^\sharp(\Gamma)\) may take the value \(+\infty\). Since \(b_U^\Q(1)=|U|/d\), the \(n=1\) terms contribute exactly \(c_K\).

\begin{theorem}[Residue-degree obstruction]\label{thm:obstruction}
Let \(K/\Q\) be a nontrivial finite Galois extension with group \(G\), and let \(\Gamma\) be a fixed finitely generated multiplicative subgroup of \(\Q^\times\) of positive rank, viewed inside \(K^\times\). Write \(\ord(g)\) for the order of an element \(g\) of \(G\). Use the unrestricted count \(F=K,\ C=\{1\}\). In this setting we omit the filter subscript from \(P_{X,C},D_C,S_{s,C},M_{s,C}\) and \(b_C\). For each order \(f>1\) of an element of \(G\), and each fixed \(s>0\),
\begin{equation}
 S_s(X)\gg_{K,\Gamma,s,f}\frac{X^{a_f(s)}}{\log X},
 \qquad a_f(s)=\frac{1+(f-1)s}{f}. \label{eq:resdeglower}
\end{equation}
For every fixed \(T\ge1\), the contribution of ideals of absolute degree greater than one to the normalized first-moment tail \(\sum_{t>T}tP_X(t)\) has lower limit at least \(c_K^\sharp(\Gamma)>c_K\) as \(X\to\infty\). This constant is finite for \(r>1\) and infinite for \(r=1\).
For a nonnegative measure \(\nu\) on \(\N\) of finite first moment
\(\sum_{t\ge1}t\nu(t)<\infty\) and a weight exponent \(\sigma\ge0\), put
\(V_\sigma(X,\nu)=\sum_{t\ge1}t^\sigma|P_X(t)-\nu(t)|\), allowing the
value \(+\infty\). Then
\begin{equation}
 \liminf_{X\to\infty}V_1(X,\nu)\ge c_K^\sharp(\Gamma),\qquad
 \lim_{X\to\infty}V_\sigma(X,\nu)=+\infty\quad(\sigma>1).
 \label{eq:boundary}
\end{equation}
\end{theorem}
When \(r>1\), the model first moment is finite. Separating the degree-one contribution gives the additional unconditional lower bound \(\liminf_{X\to\infty} S_1(X)/\pi_K(X)\ge \sum_t t D(t)+c_K^\sharp(\Gamma)\) in the setting of Theorem~\ref{thm:obstruction}, as proved in \eqref{eq:first-moment-floor}.

For \(\Gamma=\langle2,3,5\rangle\) in \(\Q(i)\), \(r=3\), \(c_K=1/2\)
and \(a_2(2)=3/2\). Section~\ref{sec:obstruction} also treats a rank-three
group whose elements generate \(\Q(i)\) as a field and have norm one, meaning that \(\gamma\bar\gamma=1\), where the bar denotes complex conjugation. At an
inert prime their reductions lie in the subgroup of order \(p+1\) in
\(\F_{p^2}^\times\), so their index is a multiple of \(p-1\).
For both groups the second moment satisfies
\[
 \liminf_{X\to\infty}\frac{(\log X)S_2(X)}{X^{3/2}}\ge\frac{329}{648}.
\]
For the rational group Corollary~\ref{cor:gauss-refined} raises the
coefficient to \(655\zeta(3)/(14\pi^4)\). At \(s=2<r\), the scale \(X^{3/2}/\log X\) already exceeds the
predicted \(\Li(X)\) when all prime ideals are included in the count.
At weight one the inert ideals contribute a lower limit of at least
\((5887/12000)\zeta(3)\) to every fixed normalized first-moment tail for
the rational group, and at least \(251/432\) for the norm-one group
(Sections~\ref{sec:refined} and~\ref{sec:norm-one}).
Theorem~\ref{thm:refined-tail} gives the classwise lower coefficients
for all positive moment orders. For the norm-one group,
Proposition~\ref{prop:norm-tail} also gives a lower limit for the
full normalized mean of at least \(\tfrac32\sum_{t\ge1}tD(t)\).

\subsection{Antecedents and the proof}\label{sec:intro-history}
\paragraph{Primitive roots and prescribed indices.}
For the rational primitive-root problem, an admissible integer base is an integer other than \(-1\) or a perfect square. For each such base, Hooley proved the primitive-root density assuming GRH for the relevant splitting fields \cite{Hooley1967}.
Cooke and Weinberger treated the number-field problem
\cite[Theorem~1.1]{CookeWeinberger1975}. Lenstra works over global fields. His formulation includes a finitely generated subgroup and a Frobenius restriction
\cite[Theorem~(3.1)]{Lenstra1977}. Wagstaff related
prescribed indices to pseudoprimes and considered their mean
\cite{Wagstaff1982}. Murata obtained conditional asymptotics for a
prescribed index \cite{Murata1991}. Moree surveys these developments
\cite{MoreeSurvey}. For rational groups of higher rank, Pappalardi studied
how large the reduction is at almost all primes and the conditional
density for index one
\cite{Pappalardi1996,Pappalardi1997}. Cangelmi and Pappalardi
calculated higher-rank constants, improved the GRH error term and gave an
unconditional upper estimate
\cite[Theorems~1--2 and p.~123, (14)]{CangelmiPappalardi1999}.
Sieve methods were used by Gupta and Murty \cite{GuptaMurty1984} and Heath-Brown \cite{HeathBrown1986} to obtain lower bounds. For instance, at least one of $2,3,5$ is a primitive root at infinitely
many rational primes. Pappalardi and Susa obtained prescribed-index
densities in rank at least two \cite[Theorem~1]{PappalardiSusa2013}.
Abdullah, Mustafa and Pappalardi studied the algebraic constants for groups
containing negative rationals \cite[Theorem~1]{AbdullahEtAl2021}.
Nontrivial intersections between fields obtained by adjoining roots of the generators account for correction factors
in these constants, as in the treatments by Moree and Stevenhagen
and by Akbary and Fakhari \cite{MoreeStevenhagen2014,AkbaryFakhari2024}.

\paragraph{Weighted indices over the rationals.}
The rational fixed-index problem already has the strict threshold
$\theta<r/(r+1)$. Felix gives a prescribed-index theorem for groups
generated by independent integers and a power saving for the mean of
$\log I_p^\Q$ under a common half-plane
\cite[Theorems~3.1.3 and 3.1.5]{FelixThesis2011}. Pappalardi and Susa
explicitly record the common-half-plane extension of their fixed-index
asymptotic \cite[p.~322]{PappalardiSusa2013}. Pappalardi had formulated the
more general weighted-index problem \cite[p.~377]{Pappalardi1995}.
Bach, Lukes, Shallit and Williams studied the logarithmic weight for base
two \cite{BachEtAl1996}. Fomenko, Felix and Murty, and Felix in higher
rank developed the logarithmic mean-value theory
\cite{Fomenko2004,FelixMurty2012,Felix2013}. For one rational base, Moree
studied the order and index in congruence classes
\cite{Moree2005,Moree2006,Moree2006III}, and Felix studied density
constants for arbitrary sets of indices \cite{Felix2015}.

\paragraph{Index distributions over number fields.}
For a number field, Ziegler treated a single algebraic number
\cite{Ziegler2006}, and Sgobba studied conditions on the orders and
indices of several separate generators under GRH
\cite[Theorems~1 and~3]{Sgobba2021}. J\"arviniemi and Perucca and,
subsequently, J\"arviniemi, Perucca and Sgobba studied the map sending a prime to the tuple of residual indices of several subgroups and the densities of the primes giving prescribed tuples
\cite{JP2023,JPS2025}. For a single generator with positive primitive-root density, Perucca and Shparlinski bound the ratio of this density to its Artin constant. If \(j\) is the largest integer for which the generator has a \(j\)-th root in \(K\), the constant is the product over primes \(\ell\) of \(1-1/(\ell-1)\) for \(\ell\mid j\) and \(1-1/(\ell(\ell-1))\) for \(\ell\nmid j\) \cite[\S1]{PeruccaShparlinski2025}. Perucca gives a closed formula over a general number field, and Chan obtains sharp bounds for quadratic fields \cite{Perucca2026,Chan2026}.
For a single torsion-free group, the theorem of
Moree, Perucca and Sgobba \cite[Theorem~1 and Lemma~5]{MoreePeruccaSgobba2024}
has the same coefficients $D_C(t)$. Under GRH their error for an arbitrary
set $S\subseteq\N$ in the unnormalized count is
$O_{K,F,\Gamma}(X/(\log X)^{2-1/(r+1)})$.
The implied constant is independent of $S$ and $C$. Write $P_{X,C}(S)=\sum_{t\in S}P_{X,C}(t)$ and $D_C(S)=\sum_{t\in S}D_C(t)$. The prime ideal theorem in their (2) gives $\pi_K(X)=X/\log X+O_K(X/\log^2 X)$. Dividing the count by $\pi_K(X)$ gives
\[
 P_{X,C}(S)-D_C(S)
 =\left(\frac{X}{\pi_K(X)\log X}-1\right)D_C(S)
     +O_{K,F,\Gamma}\big((\log X)^{-r/(r+1)}\big).
\]
The first term is $O_K(1/\log X)$ since $0\le D_C(S)\le1$. To pass to the full sum of absolute errors, put $a_t=P_{X,C}(t)-D_C(t)$ and take $S_+=\{t:a_t>0\}$ and $S_-=\{t:a_t<0\}$. Then
\[
 \sum_t|a_t|
 =\big(P_{X,C}(S_+)-D_C(S_+)\big)
   +\big(D_C(S_-)-P_{X,C}(S_-)\big).
\]
The same bound applies to each term, even though these sets depend on $X$, and an empty set contributes zero. This yields the unweighted total variation bound \(O((\log X)^{-r/(r+1)})\).

\noindent{\small\begin{tabularx}{\linewidth}{@{}l l >{\raggedright\arraybackslash}X@{}}
\toprule
Estimate over a number field under GRH & Rank & Normalized discrepancy\\
\midrule
Moree--Perucca--Sgobba, Thm.~1 & \(r\ge1\) &
Unweighted, \(O((\log X)^{-r/(r+1)})\) for torsion-free groups.\\
Theorem~\ref{thm:law} & \(r\ge2\) & Weighted by \(t^\sigma\), with a power saving for \(0\le\sigma<(r-1)/(r+2)\), also with torsion.\\
\bottomrule
\end{tabularx}}\par
Both bounds are uniform over the Frobenius filter in a fixed extension. At rank one the balance in our proof gives zero saving even at zero weight.

\paragraph{Weighted sums and averages over generators.}
For a function \(\Phi:\N\to\C\), its Möbius transform is the Dirichlet convolution \(\Delta_\Phi(n)=\sum_{d\mid n}\mu(d)\Phi(n/d)\). Write \(\tau_k(n)\) for the number of ordered \(k\)-tuples of positive integers with product \(n\), put \(\tau=\tau_2\) \cite[Ch.~2]{Apostol1976}. For a fixed rational
integer base, the GRH theorem of Felix and Murty
\cite[Theorem~1.7]{FelixMurty2012} assumes
$|\Delta_\Phi(n)|\ll\tau_k(n)^R(\log n)^\alpha$ for fixed positive integers
$k,R$ and $0\le\alpha<1$, for $n\ge2$. In Sgobba's unconditional
theorem for a group over a number field
\cite[(3), Theorem~8 and (8)]{Sgobba2025}, a sufficient condition is
$\sum_{n>z}|\Delta_\Phi(n)|/\varphi(n)\ll z^{-\eta}$ for some $0<\eta\le2$.
For \(\Phi=\ind_{\{1\}}\), \(\Delta_\Phi=\mu\) and the latter series diverges on primes. For \(\Phi(t)=t^s\), \(s>0\), one has \(\Delta_\Phi(p)=p^s-1\). The first criterion would require \(p^s-1\ll(\log p)^\alpha\), and the prime subseries \(\sum_p(p^s-1)/(p-1)\) in the second diverges.

Goldfeld and Stephens obtained early average results for primitive roots
\cite{Goldfeld1968,Stephens1969}. In Ambrose's theorem on prime ideals
the generators vary over tuples in each residue field \cite{Ambrose2014}.
Akbary and Felix average functions of the index over bases and primes
\cite[Theorem~1.4]{AkbaryFelix2018}. Menici and Pehlivan average
prescribed-index counts over rational groups
\cite[Theorem~1]{MeniciPehlivan2016}. Kurlberg and Pomerance treat the
mean order of one rational base, and Pehlivan studies powers of the order
for a higher-rank group \cite{KurlbergPomerance2013,Pehlivan2016}.
A power of the order is $(q_{\p}-1)^s I_{\p}^{-s}$.
Pehlivan also bounds the number of rational primes with
$I_p^\Q\ge L$ by $O_\Gamma(\pi(X)L^{-r})$, for $1\le L\le\log X$ under GRH
\cite[Theorem~9 of the preprint version]{Pehlivan2016}.

\paragraph{Splitting type and effective estimates.}
At inert primes of real quadratic fields, Ishikawa and Kitaoka and
Chen, Kitaoka and Yu studied the image of the unit group
\cite{IshikawaKitaoka1998,ChenKitaokaYu2000}. A fundamental unit generates the units of a real quadratic field modulo \(\{1,-1\}\) \cite[Ch.~5]{MilneANT}. If this unit has norm one and \(p\) is inert, its residual index at the prime ideal above \(p\) is divisible by \(p-1\) \cite[p.~167]{ChenKitaokaYu2000}. Roskam, Cohen and Kimmel studied
multiplicative orders at rational primes of specified splitting type
\cite{Roskam2002,Cohen2007,Kimmel2024}. Section~\ref{sec:obstruction}
uses restrictions of this kind to count the contribution of higher-degree
prime ideals to positive moments.

The Kummer degree estimate used in Section~\ref{sec:model} is due to Perucca and Sgobba
\cite[Theorem~1.1]{PeruccaSgobba2019}. An effective Chebotarev estimate bounds the error in counting primes by Frobenius class. Lagarias and Odlyzko reduce the count to cyclic subgroups and express a weighted prime-power sum in terms of zeros of \(L\)-functions
\cite{LagariasOdlyzko1977}. For the cyclotomic--Kummer fields, Sgobba
gives the required discriminant bound and an effective estimate for a
single divisibility level under GRH
\cite[Proposition~9 and Lemma~24, (34) in arXiv v2]{Sgobba2023}. The small-reduction
estimate follows the arguments of Matthews, Gupta and Murty, and
Narkiewicz \cite{Matthews1982,GuptaMurty1984,Narkiewicz1987}. See also
Graves for multiplicative monoids of algebraic integers (sets containing one and closed under multiplication) \cite[Theorem~5 of the preprint version]{Graves2013}
and Cohen for algebraic numbers \cite[Lemma~1.7 of the preprint version]{Cohen2007}.

\paragraph{Proof strategy.}
The proof of Theorem~\ref{thm:law} in Section~\ref{sec:law} cuts off
the whole divisibility level \(n=tv\) in \eqref{eq:coeff} and sums
absolute errors with weight \(t^\sigma\). This gives three contributions.
Below the cutoff, Lemma~\ref{lem:levels} gives a Chebotarev estimate
uniform in \(n\). Above it, grouping the omitted divisors by prime lets
Lemma~\ref{lem:tail} bound their combined empirical contribution through
the full residual index. The degree bound \eqref{eq:degree} controls
the remaining tail of the algebraic coefficients. Balancing the first
two errors selects the cutoff \(X^u\), at which the third error is
strictly smaller. Dividing by \(\pi_K(X)\) gives Theorem~\ref{thm:law}.
The Jordan divisor identity then identifies the model moment, and the
weighted estimate gives Corollary~\ref{cor:mom}. Section~\ref{sec:inputs}
establishes the three inputs.

In the rational prescribed-index proof of Pappalardi and Susa \cite[§5, p.~326]{PappalardiSusa2013}, cutting off prime divisors at \(y\) leaves \(2^{\pi(y)}\) divisors of their product. At index one the model-tail majorant has size \(\Li(X)y^{-r}\). For this majorant to yield a relative saving \(X^{-c}\) with \(c>0\), one needs \(y\gg X^{c/r}\). Then \(\log(2^{\pi(y)})=\pi(y)\log2\gg y/\log y\), so summing a separate error bound of size \(X^{\theta+\varepsilon}\) for every such divisor exceeds the target error.

Moree, Perucca and Sgobba \cite[Lemma~5]{MoreePeruccaSgobba2024} use terms of sizes \(X/(y^r\log X)\) and \(Xy/\log^2 X\). Equating them gives \(y^{r+1}=\log X\). At \(y=(\log X)^{1/(r+1)}\), each term has size \(X/(\log X)^{1+r/(r+1)}\). Dividing by \(X/\log X\) gives the logarithmic saving in the table.

Felix \cite[§2.4 and pp.~53--54]{FelixThesis2011} groups divisor contributions at primes with large index and uses a cutoff by divisor size in rational-base problems. One balance in his logarithmic-moment argument equates \(\theta+u\) and \((1-u)(r+1)/r\). In Section~\ref{sec:law} this balance gives a power saving for the sum of all absolute discrepancies weighted by a positive power of the index, for a fixed group over \(K\) and uniformly in the filter.

Section~\ref{sec:obstruction} proves the higher-degree bounds and their
classwise and norm-one refinements, evaluates the two Gaussian examples,
and extends the subfield growth mechanism beyond Galois extensions.
Section~\ref{sec:range} gives the rank criteria, their conditional
illustrations, and the endpoint and rank-one limitations.
Section~\ref{sec:conclusions}
summarizes the results, their relation to earlier work, and the remaining
questions.

\smallskip
\noindent\textbf{Notation used across sections.}\par\nobreak
\noindent{\small\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\(I_\p,\ \mathcal I_{\Pp}\) & Residual index at a good prime and inertia subgroup for a chosen prime above \(\Pp\), respectively.\\
\(K_n,\ E_n,\ F\cap K_n\) & Division field, compositum \(FK_n\), and intersection of the two defining fields.\\
\(\mathfrak d_{L/K_n},\ d_L\) & For an extension \(L/K_n\), its relative discriminant ideal and the absolute value of the discriminant of \(L/\Q\).\\
\(\mu_n,\ \mu(n)\) & Group of \(n\)-th roots of unity and value of the arithmetic Möbius function.\\
\(A_n(X),\ \pi_U(Y)\) & Counts of filtered prime ideals of norm at most \(X\) with \(n\mid I_\p\), and of good unramified rational primes up to \(Y\) in class \(U\).\\
\bottomrule
\end{tabularx}}\par

\section{Divisibility, field degrees, and small reduction groups}\label{sec:inputs}
We first prove the splitting criterion and the convergence, nonnegativity and total mass of \(D_C\). We then establish the uniform divisibility count of Lemma~\ref{lem:levels} under \(\mathcal Z(\theta)\) and the unconditional bound of Lemma~\ref{lem:tail} for large residual indices.

\subsection{Splitting conditions and the algebraic measure}\label{sec:model}

For a fixed filter \(C\) and \(n\ge1\), let
\[
 A_n(X)=\#\{\p\in\mathcal P_C(X):n\mid I_\p\}.
\]
As in \(B_n\), the dependence of \(A_n(X)\) on \(C\) is implicit.
We first identify the limit of \(A_n(X)/\pi_K(X)\) at each fixed
\(n\) by expressing the divisibility condition as complete splitting.
The degree estimates then give absolute convergence of the Möbius
series defining \(D_C\). A finite sieve establishes its nonnegativity,
and Möbius inversion recovers its divisibility densities and total mass.
These steps construct the algebraic model without a zero hypothesis.

\paragraph{Division fields and restriction of automorphisms.}
For each fixed generator \(\gamma_j\) of \(\Gamma\), choose
\(\beta_j\) in the fixed algebraic closure with \(\beta_j^n=\gamma_j\). If \(\gamma=\prod_j\gamma_j^{e_j}\), with \(e_j\in\Z\), then every \(n\)-th root of \(\gamma\) has the form \(\xi\prod_j\beta_j^{e_j}\), \(\xi\in\mu_n\). Thus \(K_n=K(\mu_n,\beta_1,\ldots,\beta_{m_\Gamma})\) is the common splitting field of \(Z^n-1\) and \(Z^n-\gamma_j\) for \(1\le j\le m_\Gamma\). These polynomials are separable in characteristic zero, so \(K_n/K\) is finite Galois. Hence \(E_n/K\) is finite Galois as well.

Put \(G_n=\Gal(K_n/K)\). Since \(F\) and \(K_n\) are Galois over \(K\), so is their intersection \(F\cap K_n\). Restriction gives
\begin{equation}
 \Gal(E_n/K)\ \simeq\
 \{(a,b)\in G_F\times G_n:a|_{F\cap K_n}=b|_{F\cap K_n}\}.
 \label{eq:model-fibre}
\end{equation}
Indeed, \(F\) and \(K_n\) generate \(E_n\), so the map is injective, and both restrictions agree on their intersection. The image of \(H_n\) in \(G_F\) has fixed field \(F\cap E_n^{H_n}=F\cap K_n\). The correspondence between subgroups and fixed fields \cite[Ch.~3]{MilneFT} identifies this image with \(\Gal(F/(F\cap K_n))\). Given a compatible pair \((a,b)\), the extension theorem for field embeddings extends \(b\) from \(K_n\) to a \(K\)-embedding of \(E_n\) into the algebraic closure. Normality of \(E_n/K\) makes this embedding an automorphism \(\widetilde b\) of \(E_n\) \cite[Ch.~2]{MilneFT}. Then \(a(\widetilde b|_F)^{-1}\) fixes \(F\cap K_n\). Choose \(h\in H_n\) with this restriction to \(F\). The element \(h\widetilde b\) induces the prescribed pair, proving \eqref{eq:model-fibre}.

Taking \(b=1\) in \eqref{eq:model-fibre} shows that restriction to
\(F\) gives an isomorphism
\(H_n\to\Gal(F/(F\cap K_n))\). Since \(E_n/K_n\) is Galois, taking
orders and applying the tower formula gives
\[
 [E_n:K_n]=|H_n|=[F:F\cap K_n],
 \qquad
 [E_n:K]=[E_n:K_n][K_n:K].
\]
The same restriction maps \(B_n\) bijectively onto the set
\(C\cap\Gal(F/(F\cap K_n))\), hence
\[
 |B_n|=|C\cap\Gal(F/(F\cap K_n))|.
\]
Substituting these identities and \(k_n=[K_n:K]\) into
\(b_C(n)=|B_n|/[E_n:K]\) from \eqref{eq:coeff} gives
\begin{equation}
 \begin{gathered}
 H_n\simeq\Gal(F/(F\cap K_n)),\qquad [E_n:K]=k_n[F:F\cap K_n],\\
 b_C(n)=\frac{|C\cap\Gal(F/(F\cap K_n))|}{k_n[F:F\cap K_n]}.
 \end{gathered}
 \label{eq:model-intersection}
\end{equation}
Here \(\Gal(F/(F\cap K_n))\) is viewed as a subgroup of \(G_F\). For \(h\in B_n\) and \(\eta\in\Gal(E_n/K)\), the restriction of \(\eta h\eta^{-1}\) to \(K_n\) is trivial. Its restriction to \(F\) is conjugate in \(G_F\) to \(h|_F\), hence lies in \(C\). This proves conjugacy invariance in the full group, as required for the density calculation.

\paragraph{The splitting criterion.}
Let \(\p\) be a good prime over \(p\) and put \(q=q_\p=p^{\deg(\p)}\). If \(p\mid n\), then \(p\nmid q-1\), so \(n\nmid I_\p\) by \eqref{eq:index}. For \(p\nmid n\), cyclicity of \(k_\p^\times\) \cite[proof of Prop.~4.19]{MilneFT} gives
\[
 n\mid I_\p
 \quad\Longleftrightarrow\quad
 n\mid q-1\ \text{ and }\
 \operatorname{red}_{\p}(\gamma_j)\in(k_\p^\times)^n\quad(1\le j\le m_\Gamma).
\]
These conditions say precisely that \(Z^n-1\) and all \(Z^n-\operatorname{red}_\p(\gamma_j)\) split over \(k_\p\). Since \(p\nmid n\) and the generators are units at \(\p\), all these reductions are separable. At a prime of \(K_n\) above \(\p\), distinct roots of each polynomial have distinct residues. Inertia fixes those residues and therefore each root, so \(K_n/K\) is unramified there. Frobenius fixes a root exactly when its residue lies in \(k_\p\). As the roots generate \(K_n\), this proves
\begin{equation}
 n\mid I_\p \quad\Longleftrightarrow\quad
 \p\text{ splits completely in }K_n/K
 \qquad(\p\text{ admissible},\ p\nmid n).
 \label{eq:split}
\end{equation}

An admissible \(\p\) with \(p\nmid n\) is also unramified in \(E_n/K\). Its inertia fixes both \(F\) and \(K_n\), hence their compositum. Its Frobenius restricts to the Frobenius on each of these two fields by the common \(q\)-power action. Therefore such a prime satisfies the splitting condition and the filter precisely when its Frobenius class in \(E_n/K\) is contained in \(B_n\). For fixed \(n\), the bad primes, the primes ramified in \(F/K\), and those over rational prime divisors of \(n\) form a finite set. Apply the fixed-field Chebotarev density theorem \cite[§1, (1.1)]{LagariasOdlyzko1977} to each conjugacy class in \(B_n\), and to \(K/K\) for the denominator. It gives
\begin{equation}
 \lim_{X\to\infty}\frac{A_n(X)}{\pi_K(X)}=b_C(n),
 \qquad 0\le b_C(n)\le \frac{|H_n|}{[E_n:K]}=\frac1{k_n}.
 \label{eq:model-fixed}
\end{equation}
These assertions include \(B_n=\varnothing\). The use of Chebotarev here is at a fixed level.

\paragraph{Degree and absolute convergence.}
By the structure theorem for finitely generated abelian groups, fix, independently of \(n\), \(r\) lifts \(g_1,\ldots,g_r\in\Gamma\) of a basis of the free abelian group \(\Gamma/\Gamma_{\rm tor}\). They generate a torsion-free group \(\Gamma_0\) of rank \(r\), and \(\Gamma=\Gamma_{\rm tor}\times\Gamma_0\).

To bound \([K_n:K]\), we use the Kummer degree theorem of Perucca
and Sgobba \cite[Theorem~1.1]{PeruccaSgobba2019}. Their theorem states that for any number field \(P\) and any finitely generated torsion-free subgroup \(\Lambda\subset P^\times\) of rank \(a>0\), there is an integer \(c(P,\Lambda)\ge1\) such that for every \(n\ge1\)
\[
 \frac{n^a}{[P(\mu_n,\Lambda^{1/n}):P(\mu_n)]}\quad\text{is an integer dividing }c(P,\Lambda).
\]
Applying this with \((P,\Lambda)=(K,\Gamma_0)\) and using \(\Gamma_0\subset\Gamma\) gives
\[
 [K_n:K(\mu_n)]
 \ge [K(\mu_n,\Gamma_0^{1/n}):K(\mu_n)]
 \ge \frac{n^r}{c(K,\Gamma_0)}.
\]
This also holds when \(n\) and \(|\Gamma_{\rm tor}|\) have a common factor. Moreover,
\[
 [K(\mu_n):K]=[\Q(\mu_n):K\cap\Q(\mu_n)]
 =\frac{\varphi(n)}{[K\cap\Q(\mu_n):\Q]}
 \ge\frac{\varphi(n)}{[K:\Q]}.
\]
By the tower formula, \(k_n=[K_n:K(\mu_n)][K(\mu_n):K]\). Combining the two degree bounds above with \eqref{eq:model-fixed} therefore gives, with \(c_1=[K:\Q]c(K,\Gamma_0)\),
\begin{equation}
 k_n\ge\frac{\varphi(n)n^r}{c_1},
 \qquad
 0\le b_C(n)\le\frac{c_1}{\varphi(n)n^r}.
 \label{eq:degree}
\end{equation}
This fixed choice of \(\Gamma_0\) makes this constant independent of \(n,F,C\).

The standard divisor estimate and Euler's product formula \cite[Theorems~13.12 and~2.4]{Apostol1976} give, for every \(\lambda>0\),
\begin{equation}
 \tau(n)\ll_\lambda n^\lambda,\qquad
 \frac{n}{\varphi(n)}=\prod_{\ell\mid n}(1-\ell^{-1})^{-1}\le\tau(n).
 \label{eq:model-divisors}
\end{equation}

Fix \(0\le s<r\) and choose \(0<2\lambda<r-s\). All terms in the following regrouping are nonnegative. For \(n=tv\) the sum contains at most \(\tau(n)\) terms, each with \(t^s|\mu(v)|\le n^s\). Using \eqref{eq:degree} and then \eqref{eq:model-divisors} gives
\begin{align}
 \sum_{t,v\ge1}t^s|\mu(v)|b_C(tv)
 &=\sum_{n\ge1} b_C(n)\sum_{t\mid n}t^s|\mu(n/t)| \notag\\
 &\le c_1\sum_{n\ge1} n^{-1-r+s}\tau(n)\frac n{\varphi(n)}
 \ll_{K,\Gamma,\lambda}\sum_{n\ge1}n^{-1-r+s+2\lambda}<\infty .
 \label{eq:abs}
\end{align}
The last series converges because \(r-s-2\lambda>0\). Thus, for each \(t\), the series defining \(D_C(t)\) in \eqref{eq:coeff} converges absolutely. The triangle inequality then gives
\[
 \sum_{t\ge1}t^s|D_C(t)|
 \le\sum_{t,v\ge1}t^s|\mu(v)|b_C(tv)<\infty.
\]
This absolute convergence also justifies the subsequent rearrangements.

\paragraph{Nonnegativity and total mass.}
For \(t\ge1\) and \(z\ge2\), put
\[
 Q_z=\prod_{\substack{\ell\le z\\ \ell\ \mathrm{prime}}}\ell.
\]
For a condition \(A\), write \(\ind_A=1\) if \(A\) holds and \(\ind_A=0\) otherwise. For every positive integer \(I\),
\begin{equation}
 \mathbf1_{t\mid I}\prod_{\ell\mid Q_z}
       (1-\mathbf1_{t\ell\mid I})
   =\sum_{v\mid Q_z}\mu(v)\mathbf1_{tv\mid I}.
 \label{eq:model-finite}
\end{equation}
If \(t\nmid I\), both sides vanish. For \(I=tm\), both sides equal \(\ind_{\gcd(m,Q_z)=1}\) by finite inclusion--exclusion.

Sum \eqref{eq:model-finite} over \(\p\in\mathcal P_C(X)\) with \(I=I_\p\), and divide by \(\pi_K(X)\). Taking \(X\to\infty\) for fixed \(z,t\) gives the finite sum \(\sum_{v\mid Q_z}\mu(v)b_C(tv)\) by \eqref{eq:model-fixed}. It is nonnegative since the left-hand side counts a set. A squarefree \(v\) omitted from this sum has a prime divisor greater than \(z\), hence \(v>z\). Nonsquarefree \(v\) have \(\mu(v)=0\). Therefore
\[
 \left|D_C(t)-\sum_{v\mid Q_z}\mu(v)b_C(tv)\right|
 \le\sum_{v>z}|\mu(v)|b_C(tv)\longrightarrow0
 \qquad(z\to\infty)
\]
by \eqref{eq:abs}. Thus \(D_C(t)\) is a limit of nonnegative numbers. This argument takes \(X\to\infty\) at a fixed sieve cutoff before passing to the limit in the algebraic series.

The measure recovers each divisibility density. Fix \(n\ge1\). The subseries
of \eqref{eq:abs} with \(s=0\) and \(n\mid t\) justifies the rearrangement
\[
 \sum_{j\ge1}D_C(nj)
 =\sum_{j,v\ge1}\mu(v)b_C(njv)
 =\sum_{m\ge1}b_C(nm)\sum_{v\mid m}\mu(v)=b_C(n).
\]
In particular, taking \(n=1\) gives
\begin{equation}
 \sum_{t\ge1}D_C(t)
   =\sum_{n\ge1} b_C(n)\sum_{v\mid n}\mu(v)
   = b_C(1)=\frac{|C|}{|G_F|}.
 \label{eq:model-mass}
\end{equation}
The last equality uses \(K_1=K,\ E_1=F,\ H_1=G_F,\ B_1=C\). The total mass lies in \([0,1]\) and is one when \(C=G_F\).

The degree estimate \eqref{eq:degree} will also control the weighted
tail of the model coefficients beyond a growing cutoff in
Section~\ref{sec:law}, giving \eqref{eq:law-model-tail}. The density
arguments above use Chebotarev only at fixed levels. For a quantitative
comparison with the empirical measures, the next lemma supplies an
error estimate uniform over the levels that grow with \(X\).

\subsection{A uniform estimate at a single level}\label{sec:level}
The fixed-level density in \eqref{eq:model-fixed} must now be made
quantitative for levels that grow with \(X\). We need one bound for
\(A_n(X)-b_C(n)\pi_K(X)\), uniform both in the level and in the
Frobenius filter. Under GRH, Sgobba's cyclotomic--Kummer count has an error
$O_{F,\Gamma_0}(\sqrt X\log(m_{\rm cyc}X))$ at cyclotomic level $m_{\rm cyc}$ for a
fixed torsion-free group $\Gamma_0$ and a Frobenius filter
\cite[Lemma~24, (34) in arXiv v2]{Sgobba2023}, using Serre's effective
Chebotarev theorem \cite[\S2.4, Theorem~4, formula (14R) and
Remark~1]{Serre1981}. Cojocaru gives a related estimate under a zero
bound for a Galois extension of \(\Q\)
\cite[Lemma~3(2)]{Cojocaru2004}.

Here we need the common zero bound \(\mathcal Z(\theta)\) over a
general base field, including groups with torsion. To preserve
uniformity as the fields vary with \(n\), the proof retains their
degrees and discriminants in the explicit formula until the count is
descended to \(K\). This yields the single error constant for
\(1\le n\le X\) used below.

\begin{lemma}[Divisibility counts]\label{lem:levels}
Assume $\mathcal Z(\theta)$, where $1/2\le\theta<1$. For every
$\lambda>0$, uniformly in $1\le n\le X$ and in $C$,
\begin{equation}
 A_n(X)=b_C(n)\pi_K(X)+O_{K,F,\Gamma,\theta,\lambda}(X^{\theta+\lambda}).
 \label{eq:An}
\end{equation}
The same estimate holds with $\Li(X)$ in place of $\pi_K(X)$.
\end{lemma}

\begin{proof}
Fix $n$ for the moment. Put $L=E_n$, $H=H_n=\Gal(L/K_n)$ and
$h=|H|$. For any number field \(M\), write \(n_M=[M:\Q]\) and let \(d_M\) be the absolute value of its discriminant over \(\Q\). The root discriminant of \(M\) is \(d_M^{1/n_M}\). We first bound \(\log d_L/n_L\), since this controls the dependence on the varying fields in the error after descent to \(K\).
An element of $H$ fixing $F$ fixes both
fields generating $L=FK_n$. Restriction is therefore injective on $H$,
and
\begin{equation}
 h\le [F:K],\qquad n_{K_n}=k_n[K:\Q],\qquad n_L=h k_n[K:\Q].
 \label{eq:level-degrees}
\end{equation}
The set $B_n$ is a union of at most $h$ conjugacy classes of $H$.

Let \(w=|\Gamma_{\rm tor}|\). Since \(\Gamma_{\rm tor}=\mu_w\), its \(n\)-th roots form \(\mu_{wn}\). Thus \(L=F(\mu_{wn},\Gamma_0^{1/n})\), also when \((w,n)>1\).
To bound \(\log d_L/n_L\), we use Sgobba's discriminant estimate \cite[Proposition~9]{Sgobba2023}. Let \(P\) be any number field, let \(\Lambda\subset P^\times\) be fixed, finitely generated and torsion-free of rank \(a>0\), and let \(m,n\ge1\) with \(n\mid m\). Write \(W=P(\mu_m,\Lambda^{1/n})\) and let \(s_{\Lambda}\) be the product of the rational primes below the prime ideals of \(P\) at which some element of \(\Lambda\) is not a local unit, with empty product one. The estimate is
\[
 \frac{\log d_W}{[W:\Q]}\le\log(\varphi(m)m n^a)+\log(s_{\Lambda} d_P).
\]
Take \(P=F, \Lambda=\Gamma_0, m=wn\), so \(W=L\). Writing \(S_0=s_{\Lambda}\) for this choice gives
\begin{align}
 \frac{\log d_L}{n_L}
 &\le \log\big(\varphi(wn)wn\,n^r\big)+\log(S_0d_F)\notag\\
 &\le (r+2)\log n+2\log w+\log(S_0d_F),\notag\\
 \frac{\log d_L+n_L}{k_n}
 &=h[K:\Q]\left(1+\frac{\log d_L}{n_L}\right)
   \ll_{K,F,\Gamma}\log(2n).
 \label{eq:level-rd}
\end{align}
The last estimate includes $n=1$ and $d_L=1$.

We next use the explicit formula to estimate sums over powers of prime ideals of \(K_n\) selected by a Frobenius class. For a nonzero integral ideal \(\mathfrak a\) in any number field \(M\),
write \(\Nm\mathfrak a=|\mathcal O_M/\mathfrak a|\) for its absolute
norm. In particular \(\Nm\p=q_\p\) for primes of \(K\).
For a conjugacy class \(U\) of \(H\), choose \(g\in U\) and put \(a=|U|/h\). We write \(\ind_U(x)=\ind_{x\in U}\) for its indicator function. Let \(H_g=\langle g\rangle\), \(h_g=|H_g|\), and let \(P_g=L^{H_g}\) be the fixed field of \(H_g\). For \(y\ge2\), write \(\psi_U(y)\) for the
sum of $\log\Nm\Pp$ over $\Pp^j$ with $(\Nm\Pp)^j\le y$, where
$\Pp$ is a prime of $K_n$ unramified in $L$, $j\ge1$, and the \(j\)-th power of any representative of its Frobenius class belongs to \(U\). For \(\chi\in\widehat H_g=\operatorname{Hom}(H_g,\C^\times)\), use the primitive Hecke \(L\)-function \(L(z,\chi)\) over \(P_g\) attached by abelian reciprocity, with finite conductor ideal \(\mathfrak f_\chi\) and arithmetic Frobenius convention \cite[Ch.~V, \S3 and Ch.~VIII, \S10, pp.~261--263]{MilneCFT}. Let \(\rho_\chi=\beta_\chi+i\gamma_\chi\) run over its zeros
in the open critical strip, with multiplicity. For $v\in H_g$,
orthogonality of the characters of the cyclic group $H_g$ gives
\[
 \sum_\chi\overline{\chi(g)}\chi(v)=\sum_\chi\chi(g^{-1}v)
   =h_g\ind_{\{g\}}(v).
\]
Let \(Z_H(g)=\{b\in H:bg=gb\}\) be the centralizer of \(g\), and write \(\operatorname{Ind}_{H_g}^{H}\) for induction of class functions from \(H_g\) to \(H\). Inducing \(h_g\ind_{\{g\}}\) gives, at \(x\in H\),
\[
 \operatorname{Ind}_{H_g}^{H}(h_g\ind_{\{g\}})(x)
 =\frac1{h_g}\sum_{b\in H}h_g\ind_{\{g\}}(b^{-1}xb)
 =|Z_H(g)|\ind_U(x).
\]
Indeed, the solutions of $b^{-1}xb=g$ form the coset $b_0Z_H(g)$ if
$x\in U$, for any one solution \(b_0\), and the solution set is empty
otherwise. Orbit--stabilizer gives \(a=|U|/h=1/|Z_H(g)|\). Combining the preceding two identities yields the class function used in the prime-power sum,
\[
 \ind_U=a\sum_{\chi\in\widehat H_g}\overline{\chi(g)}
             \operatorname{Ind}_{H_g}^{H}\chi .
\]
For a finite-dimensional complex representation \(\varrho\) of \(H\) on \(V\), the Artin \(L\)-function has Euler factors \(\det(1-q^{-z}\varrho(\phi)\mid V^{\mathcal I})^{-1}\). Here \(q\) is the norm of a prime of \(K_n\), \(\mathcal I\) is its inertia group in \(L/K_n\) for a chosen prime above it, \(\phi\) lifts its arithmetic Frobenius, and \(V^{\mathcal I}\) is the subspace fixed by \(\mathcal I\). The induction identity for Artin \(L\)-functions identifies the function over \(K_n\) of \(\operatorname{Ind}_{H_g}^H\chi\) with the one over \(P_g\) of \(\chi\). Thus the displayed linear combination applies to their logarithmic derivatives. The trivial character alone supplies the pole at one and has coefficient \(a\), giving the term \(ay\) in the explicit formula \cite[Lemma~4.1, (4.1)--(4.2) and Theorem~7.1]{LagariasOdlyzko1977}.

This reduction lets us apply the explicit formula of Lagarias and Odlyzko \cite[Theorem~7.1, (7.4)--(7.5)]{LagariasOdlyzko1977}, with their base field, extension field and cyclic fixed field equal to \(K_n,L,P_g\), respectively. For real \(y,T\ge2\), define the zero sum and remainder bound by
\begin{align}
 S_U(y,T)
 &=a\sum_\chi\overline{\chi(g)}
   \left(\sum_{|\gamma_\chi|<T}\frac{y^{\rho_\chi}}{\rho_\chi}
         -\sum_{|\rho_\chi|<1/2}\frac1{\rho_\chi}\right),
 \label{eq:level-zero-sum}\\
 R_U(y,T)
 &=a\left[\left(1+\frac{y\log y}{T}\right)\log d_L
       +n_L\log y+\frac{n_L y\log y\log T}{T}\right]\notag\\[-2pt]
 &\hspace{1.2em}+(\log d_L)\log y+\frac{n_{K_n} y(\log y)^2}{T}.
 \label{eq:level-remainder}
\end{align}
Then $|\psi_U(y)-ay+S_U(y,T)|\ll R_U(y,T)$ with an absolute
constant, including when \(T\) is an ordinate of a zero. The intermediate term \(n_{K_n}\log y\) in their (3.18) is covered even for \(L=\Q\), since \(a n_L=|U|n_{K_n}\ge n_{K_n}\).

We check the contribution from ramified primes to \eqref{eq:level-remainder} to keep its dependence on \(n\) explicit. For a prime $\Pp$ of $K_n$, choose a prime of $L$ above it, let $\mathcal I_{\Pp}$
be its inertia group in \(L/K_n\), the subgroup acting trivially on the residue field. Let $\phi_{\Pp}$ be a lift of
the residue-field Frobenius to its decomposition group. At a ramified prime the power map specifies an element of the quotient by inertia. Hence the coset \(\phi_{\Pp}^{\,j}\mathcal I_{\Pp}\) is independent of the chosen lift for every \(j\ge1\). The coefficient of
$\log\Nm\Pp$ at $\Pp^j$ in the logarithmic-derivative sum for the
class $U$ is
\[
 c_U(\Pp,j)=\frac1{|\mathcal I_{\Pp}|}\sum_{\eta\in \mathcal I_{\Pp}}
               \ind_U(\phi_{\Pp}^{\,j}\eta),\qquad 0\le c_U(\Pp,j)\le1 .
\]
For an eigenvalue \(\xi\) of \(\varrho(\phi_{\Pp})\) on the inertia invariants, the negative logarithmic derivative of \((1-\xi q^{-z})^{-1}\) is \((\log q)\sum_{k\ge1}\xi^k q^{-kz}\) for \(\Re z>1\), with \(q=\Nm\Pp\). Summing over the eigenvalues with multiplicity replaces \(\xi^k\) by the trace of the \(k\)-th power on the invariants. The average
$|\mathcal I_{\Pp}|^{-1}\sum_{\eta\in \mathcal I_{\Pp}}\varrho(\eta)$ projects onto
the subspace fixed by every element of inertia. Multiplying by $\varrho(\phi_{\Pp}^{\,j})$
and taking the trace gives the displayed average for the character
of $\varrho$. The characters of irreducible representations (those with no proper nonzero invariant subspace) form a basis of the class functions on \(H\). Expanding \(\ind_U\) in this basis gives
the formula for $c_U$. At an unramified prime it reduces to
$\ind_U(\phi_{\Pp}^{\,j})$.

Write $\mathfrak d_{L/K_n}$ for the relative discriminant ideal, using the same convention for the other extensions below. The
absolute change on deleting the ramified prime powers to obtain
$\psi_U(y)$ is at most
\begin{align*}
 \sum_{\Pp\mid\mathfrak d_{L/K_n}}\log\Nm\Pp
   \left\lfloor\frac{\log y}{\log\Nm\Pp}\right\rfloor
 &\le \#\{\Pp:\Pp\mid\mathfrak d_{L/K_n}\}\log y\\
 &\le\frac{\log\Nm\mathfrak d_{L/K_n}}{\log2}\log y
 \le\frac{\log d_L}{\log2}\log y .
\end{align*}
The last line uses $\Nm\Pp\ge2$ and
$d_L=d_{K_n}^{[L:K_n]}\Nm\mathfrak d_{L/K_n}$. This accounts for the $(\log d_L)\log y$
term already included outside $a$ in \eqref{eq:level-remainder}, with a constant
independent of $n$ and $U$ \cite[(3.6), (3.18)]{LagariasOdlyzko1977}.

To use \(\mathcal Z(\theta)\) in \eqref{eq:level-zero-sum}, we relate the Hecke zeros to the zeros of \(\zeta_L\). This requires the primitive Euler factors, including those at ramified primes. For a prime $\mathfrak q$ of $P_g$, write \(q_{\mathfrak q}=\Nm\mathfrak q\). In the
abelian extension $L/P_g$ let $\mathcal I_{\mathfrak q}$ be the inertia group at a prime of $L$ above it, $e=|\mathcal I_{\mathfrak q}|$, and
let \(\phi\) lift its arithmetic Frobenius. The relative residue degree \(f\) at \(\mathfrak q\) is the order of \(\phi\mathcal I_{\mathfrak q}\) in \(H_g/\mathcal I_{\mathfrak q}\). On the one-dimensional space of $\chi$, the
inertia invariants have dimension one when $\chi|_{\mathcal I_{\mathfrak q}}=1$ and zero
otherwise. Thus its primitive local factor is
\[
 L_{\mathfrak q}(z,\chi)=
 \begin{cases}
  (1-\chi(\phi)q_{\mathfrak q}^{-z})^{-1},&\chi|_{\mathcal I_{\mathfrak q}}=1,\\
  1,&\chi|_{\mathcal I_{\mathfrak q}}\ne1 .
 \end{cases}
\]
The characters trivial on $\mathcal I_{\mathfrak q}$ are those of the cyclic group $H_g/\mathcal I_{\mathfrak q}$ of order \(h_g/e\).
A character sending a generator of this quotient to a primitive \((h_g/e)\)-th root sends \(\phi\mathcal I_{\mathfrak q}\), which has order \(f\), to a primitive \(f\)-th root. Its successive powers give all characters, so evaluation takes each \(f\)-th root of unity exactly \((h_g/e)/f\) times. Using \(\prod_{\xi^f=1}(1-\xi u)=1-u^f\), one obtains
\[
 \prod_\chi L_{\mathfrak q}(z,\chi)
   =\prod_{\xi^f=1}(1-\xi q_{\mathfrak q}^{-z})^{-h_g/(ef)}
   =(1-q_{\mathfrak q}^{-fz})^{-h_g/(ef)} .
\]
This is the factor of $\zeta_L$ from the $h_g/(ef)$ primes over
$\mathfrak q$, each of norm $q_{\mathfrak q}^{f}$. Omitting a finite set of Euler
factors from a primitive $L(z,\chi)$ would multiply it by the
corresponding factors $1-\chi(\phi)q_{\mathfrak q}^{-z}$ wherever $\chi|_{\mathcal I_{\mathfrak q}}=1$.
These are nonzero for $\Re z>0$. With the primitive factors used
here the exact identity is $\zeta_L(z)=\prod_\chi L(z,\chi)$,
first for $\Re z>1$ and then by meromorphic continuation
\cite[(8.1)]{LagariasOdlyzko1977}.
Let \(\chi_{\rm triv}\) denote the trivial character. Its factor \(L(z,\chi_{\rm triv})=\zeta_{P_g}(z)\) has a simple pole at \(z=1\). All factors are holomorphic in the open critical strip. Thus the multiset of the
$\rho_\chi$ is the multiset of nontrivial zeros of $\zeta_L$.
The functional equation of \(\zeta_L\) sends each such zero \(\rho_\chi\) to \(1-\overline{\rho_\chi}\).
Applying the hypothesis on $L=E_n$ to these two zeros gives $\beta_\chi\le\theta$ and $1-\beta_\chi\le\theta$. Consequently
\[
 1-\theta\le \beta_\chi\le\theta,\qquad
 |y^{\rho_\chi}|\le y^\theta,\qquad
 |\rho_\chi|\ge 1-\theta.
\]

To bound the number of zeros, put \(A(\chi)=d_{P_g}\Nm\mathfrak f_\chi\).
Lagarias and Odlyzko \cite[Lemma~5.4, (5.12)]{LagariasOdlyzko1977}
give, for every real $v$, with an absolute implied constant,
\[
 \#\{\rho_\chi:|\gamma_\chi-v|\le1\}
 \ll \log A(\chi)+n_{P_g}\log(|v|+2).
\]
For the abelian extension \(L/P_g\), the conductor--discriminant formula gives \(\mathfrak d_{L/P_g}=\prod_\chi\mathfrak f_\chi\) \cite[Ch.~V, Theorem~3.27, p.~165]{MilneCFT}. There are \(h_g=[L:P_g]\) characters. By the discriminant formula in the tower \(L/P_g/\Q\),
\[
 \prod_\chi A(\chi)=d_{P_g}^{\,h_g}\Nm\!\left(\prod_\chi\mathfrak f_\chi\right)=d_L,
 \qquad
 \sum_\chi n_{P_g}=h_g n_{P_g}=n_L .
\]
Thus the sum of the terms \(\log A(\chi)\) contributes just \(\log d_L\) in each band \cite[proof of Theorem~7.1]{LagariasOdlyzko1977}.
Summing the preceding bound at $v=0$ gives $O(\log d_L+n_L)$ zeros
with $|\gamma_\chi|<1$. For $j\ge1$, using the centers
$v=\pm(j+1/2)$ gives $O(\log d_L+n_L\log(j+3))$ zeros in
$j\le |\gamma_\chi|<j+1$. In the latter band $|\rho_\chi|\ge j$.
Consequently,
\begin{align}
 \sum_\chi\sum_{|\gamma_\chi|<T}
    \frac{y^{\beta_\chi}}{|\rho_\chi|}
 &\ll y^\theta\left(\frac{\log d_L+n_L}{1-\theta}
     +\sum_{1\le j\le T}\frac{\log d_L+n_L\log(j+3)}{j}\right)\notag\\
 &\ll_\theta y^\theta\big(\log d_L+n_L\log(3T)\big)\log(3T).
 \label{eq:level-bands}
\end{align}
Indeed,
\[
 \sum_{1\le j\le T}\frac{\log d_L+n_L\log(j+3)}{j}
 \le \bigl(\log d_L+n_L\log(T+3)\bigr)(1+\log T).
\]
For the second sum in \eqref{eq:level-zero-sum}, \(|\rho_\chi|<1/2\) implies \(|\gamma_\chi|<1\), and \(|\rho_\chi|\ge1-\theta\). Hence
\[
 \sum_\chi\sum_{|\rho_\chi|<1/2}\frac{1}{|\rho_\chi|}
 \le \frac{1}{1-\theta}\sum_\chi\#\{\rho_\chi:|\gamma_\chi|<1\}
 \ll\frac{\log d_L+n_L}{1-\theta}.
\]
This includes real zeros. In particular the bound on the
Dedekind zeta function of \(L\) controls all the Hecke factors used in this proof.

Now set $T=y$. The terms in \eqref{eq:level-remainder} are bounded by
\[
 a\big((1+\log y)\log d_L+n_L\log y+n_L(\log y)^2\big)
       +(\log d_L)\log y+n_{K_n}(\log y)^2
 \ll (\log d_L+n_L)\log^2(3y).
\]
Since $a\le1$, $|\chi(g)|=1$ and $n_{K_n}\le n_L$, this estimate and
\eqref{eq:level-bands} give
\begin{equation}
 \psi_U(y)=ay+O_\theta\!\left(y^\theta(\log d_L+n_L)\log^2(3y)\right)
 \qquad(y\ge2).
 \label{eq:level-psi}
\end{equation}

We now remove the higher prime powers from \(\psi_U\), sum over the classes in \(B_n\), and apply partial summation to obtain a prime count. If $j\ge2$ and $(\Nm\Pp)^j\le y$, the rational prime below
$\Pp$ is at most $\sqrt y$. There are at most $n_{K_n}\sqrt y$ such
prime ideals. The powers of each contribute at most
$(\log y/\log\Nm\Pp)\log\Nm\Pp=\log y$.
Their total $O(n_{K_n}\sqrt y\log y)$ is covered by the error in
\eqref{eq:level-psi} since $\theta\ge1/2$. Let $\vartheta_{B_n}(y)$
denote the log-norm sum over the primes of $K_n$ of norm at most $y$
unramified in $L$ with Frobenius in $B_n$, and $\Pi_{B_n}(y)$ their count.
For the disjoint classes $U\subseteq B_n$, the main coefficients sum to $\sum_{U\subseteq B_n}|U|/h=|B_n|/h$. There are at most $h\le[F:K]$ such error terms. Hence
\[
 \vartheta_{B_n}(y)=\frac{|B_n|}{h}y+
 O_{F,K,\theta}\!\left(y^\theta(\log d_L+n_L)\log^2(3y)\right).
\]
Partial summation with weight \(1/\log y\), including primes of norm two, gives \cite[Theorem~4.2]{Apostol1976}
\begin{align}
 \Pi_{B_n}(X)&=\frac{\vartheta_{B_n}(X)}{\log X}
       +\int_2^X \frac{\vartheta_{B_n}(y)}{y\log^2 y}\,dy\notag\\
 &=\frac{|B_n|}{h}\Li(X)
    +O_{F,K,\theta}\!\left(X^\theta(\log d_L+n_L)\log^2(3X)\right).
 \label{eq:level-prime}
\end{align}
For the main term,
$X/\log X+\int_2^X dy/\log^2 y=\Li(X)+2/\log2$. Since \(|B_n|/h\le1\), the endpoint constant contributes at most \(2/\log2\), absorbed in the displayed error.
For the integrated error use $\log(3y)/\log y\ll1$ for $y\ge2$
and $\int_2^X y^{\theta-1}dy\le X^\theta/\theta$. In this
integration the field is fixed at the chosen level $n$, including
when $y<n$.

It remains to descend the prime count from \(K_n\) to \(K\). Each contributing prime of \(K\) will be counted \(k_n\) times, so the error in \eqref{eq:level-prime} is divided by \(k_n\). Write \(\omega(n)\) for the number of distinct prime divisors of \(n\). Discard primes of \(K_n\) above the exceptional set \(S_{\rm exc}\) or above rational primes dividing \(n\). These deletions cost at most \(k_n(|S_{\rm exc}|+[K:\Q]\omega(n))\). The inequality
$2^{\omega(n)}\le n$ also holds at $n=1$. Outside these exclusions,
both $K_n/K$ and $F/K$ are unramified by the splitting argument in
Section~\ref{sec:model}, so their compositum is unramified as well.
For a prime \(\Pp\) of \(K_n\) over \(\p\), the relative residue degree is \(f(\Pp/\p)=[\mathcal O_{K_n}/\Pp:k_\p]\), so \(\Nm\Pp=(\Nm\p)^{f(\Pp/\p)}\). If this degree is at least two, then \(\Nm\Pp\ge(\Nm\p)^2\). The number of all such $\Pp$ with norm
at most $X$ is consequently bounded by
$k_n\pi_K(\sqrt X)\le k_n[K:\Q]\sqrt X$ since at most $[K:\Q]$
primes of $K$ lie above each rational prime.

For the remaining primes, relative degree one above $\p$ is
equivalent to complete splitting in the Galois extension $K_n/K$.
There are then exactly $k_n$ primes $\Pp$ above $\p$, all with
$\Nm\Pp=\Nm\p$. Frobenius at each $\Pp$ restricts on $F$ to
a representative of the Frobenius class at $\p$ because the two
residue norms coincide. Thus either all $k_n$ pass the filter or
none do. The criterion \eqref{eq:split} identifies the contributing
$\p$ with those defining $A_n(X)$. If the residue characteristic
divides $n$, then $n\nmid I_\p$ since $I_\p\mid\Nm\p-1$.
The relative-degree restriction used in this descent leaves every
allowed absolute residue degree of $\p$ in the count. The three
possible exclusions therefore give
\[
 0\le\Pi_{B_n}(X)-k_n A_n(X)
 \le k_n\bigl(|S_{\rm exc}|+[K:\Q]\omega(n)+\pi_K(\sqrt X)\bigr).
\]
In particular \(0\le\Pi_{B_n}(X)/k_n-A_n(X)\le
|S_{\rm exc}|+[K:\Q]\omega(n)+\pi_K(\sqrt X)\). The main term from \eqref{eq:level-prime} becomes \((|B_n|/h)\Li(X)/k_n=b_C(n)\Li(X)\), since \(h k_n=[E_n:K]\). The error from the explicit formula is divided by the same \(k_n\), giving
\begin{align*}
 |A_n(X)-b_C(n)\Li(X)|
 &\ll_{K,F,\theta} X^\theta\log^2(3X)\frac{\log d_L+n_L}{k_n}\\[-2pt]
 &\hspace{2em}+|S_{\rm exc}|+[K:\Q]\omega(n)+\pi_K(\sqrt X).
\end{align*}
Using \eqref{eq:level-rd}, $\omega(n)\le\log n/\log2$ and
$\pi_K(\sqrt X)\le[K:\Q]\sqrt X$ yields
\begin{equation}
 A_n(X)=b_C(n)\Li(X)+
 O_{K,F,\Gamma,\theta}\!\left(X^\theta\log(2n)\log^2(3X)\right).
 \label{eq:level-log}
\end{equation}
For $n=1$ and $C=G_F$ the coefficient is one and $A_1(X)$ differs
from $\pi_K(X)$ by at most $|S_{\rm exc}|$. Hence
$\pi_K(X)-\Li(X)\ll_{K,F,\Gamma,\theta}X^\theta\log^2(3X)$.
Since $0\le b_C(n)\le1$, \eqref{eq:level-log} also holds with
$\pi_K(X)$ as the main-term normalization. Finally, for $1\le n\le X$,
$\log(2n)\log^2(3X)\le\log^3(3X)\ll_\lambda X^\lambda$.
The following bounds use the same constants for every filter \(C\), including the empty one. In the first two rows the degree and discriminant of the varying field are shown explicitly.
\par\smallskip\noindent
{\small\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}Xl@{}}
\toprule
Error in & Explicit scale & Constant depends on\\
\midrule
\(\psi_U(y)\), \eqref{eq:level-psi} &
\(y^\theta(\log d_L+n_L)\log^2(3y)\) & \(\theta\)\\
\(\Pi_{B_n}(X)\), \eqref{eq:level-prime} &
\(X^\theta(\log d_L+n_L)\log^2(3X)\) & \(\theta,[F:K]\)\\
\(A_n(X)\), \eqref{eq:level-log} &
\(X^\theta\log(2n)\log^2(3X)\) & \(K,F,\Gamma,\theta\)\\
\bottomrule
\end{tabularx}}\par\nobreak\smallskip\noindent
Only the absorption of the logarithms in \eqref{eq:An} requires \(n\le X\) and introduces dependence on \(\lambda\).
\end{proof}

Uniformity in the level is what permits the cutoff in Möbius inversion
to grow with \(X\). For a cutoff \(1\le Y\le X\), the errors in
Lemma~\ref{lem:levels} at levels \(n=tv\le Y\) share one constant,
so Section~\ref{sec:law}
can sum them with the divisor weights to obtain \eqref{eq:law-small}.
This accumulated error increases with \(Y\); its balance with the
omitted empirical contribution selects the cutoff in
Theorem~\ref{thm:law}. Uniformity in \(C\) survives this summation.
At \(n=1\), with the full filter, the same lemma also controls
\(\pi_K(X)-\Li(X)\), which is needed to express the moment asymptotic
with \(\Li(X)\) in Corollary~\ref{cor:mom}.

\subsection{Primes with small reduction groups}

Lemma~\ref{lem:levels} controls the divisibility levels retained in
Möbius inversion. To estimate the empirical contribution from omitted
levels, we group all omitted divisors of \(I_\p\) at each prime.
Each contributing prime has a large full residual index. For primes
of norm at most \(X\), the identity
\(I_\p=(\Nm\p-1)/|\Gamma_\p|\) reduces their count to a bound for
small reduction groups. Cohen's estimate
does this unconditionally for multiplicatively independent algebraic
numbers over a number field \cite[Lemma~5.7]{CohenThesis2004}.
Its preprint formulation \cite[Lemma~1.7]{Cohen2007} uses
\(|\Gamma_\p|<y\); taking \(y=T+1\le2T\) for \(T\ge1\) gives
the weak threshold used below. We include the proof to keep the
constant explicit and to check that the count includes prime ideals
of every residue degree.

\begin{lemma}[Small reduction groups]\label{lem:tail}
Let \(\Gamma\subset K^\times\) be a finitely generated subgroup of rank \(r\ge1\), and put \(\kappa_r=1+1/r\). For real \(T\ge1\), the number of good prime ideals \(\p\) with \(|\Gamma_\p|\le T\) is \(O_{K,\Gamma}(T^{\kappa_r})\). Consequently, for \(1\le T_0\le X\),
\begin{equation}
 \#\{\p\text{ good}:\Nm\p\le X,\ I_\p>T_0\}
 \ll_{K,\Gamma}(X/T_0)^{\kappa_r} .
 \label{eq:tail}
\end{equation}
\end{lemma}

\begin{proof}
Choose multiplicatively independent elements \(g_1,\ldots,g_r\) of \(\Gamma\), for instance the basis of \(\Gamma_0\) fixed in Section~\ref{sec:model}, and fix expressions \(g_j=a_j/b_j\) with nonzero \(a_j,b_j\in\OK\). Let \(S_{\rm frac}\) be the finite set of prime ideals dividing the principal ideal \(\bigl(\prod_{j=1}^r a_jb_j\bigr)\OK\). A prime in \(S_{\rm frac}\) can be good if the valuations in a numerator and denominator cancel. The good primes in this set contribute at most \(|S_{\rm frac}|\). We work with the chosen fractions outside \(S_{\rm frac}\).

Fix a good prime \(\p\notin S_{\rm frac}\) for which \(|\Gamma_\p|\le T\). Put \(B=\lceil T^{1/r}\rceil\), so \(1\le B\le T^{1/r}+1\le2T^{1/r}\). To each \(e\in\{0,\ldots,B\}^r\) assign the residue of \(\prod_j g_j^{e_j}\) in \(\Gamma_\p\). The domain has \((B+1)^r>T\) elements and the image at most \(T\). Two distinct vectors therefore have the same image. Their difference is a nonzero \(v\in\Z^r\) with \(\|v\|_\infty=\max_j|v_j|\le B\), and \(\prod_jg_j^{v_j}\equiv1\bmod\p\).

For each \(v=(v_1,\ldots,v_r)\in\Z^r\), write \(v_j^+=\max(v_j,0)\) and \(v_j^-=\max(-v_j,0)\). Set
\begin{align}
 U_v&=\prod_{j=1}^r a_j^{v_j^+}b_j^{v_j^-},&
 W_v&=\prod_{j=1}^r b_j^{v_j^+}a_j^{v_j^-},&
 h_v&=U_v-W_v\in\OK .
 \label{eq:tail-integer}
\end{align}
Then \(U_v/W_v=\prod_jg_j^{v_j}\), so multiplicative independence gives \(h_v\ne0\) for every \(v\ne0\). For the vector produced above, \(W_v\) is a unit at \(\p\notin S_{\rm frac}\), and the congruence implies \(h_v\in\p\). The argument also applies in the presence of torsion, since the products lie in the independent subgroup and its image has at most \(|\Gamma_\p|\) elements.

To bound the norms of these nonzero algebraic integers, put \(d=[K:\Q]\) and let \(N_{K/\Q}\) denote the field norm on elements. Fix \(H_\infty\ge2\) at least as large as \(|\iota(a_j)|\) and \(|\iota(b_j)|\) for all \(j\) and embeddings \(\iota:K\hookrightarrow\C\), independently of \(T\). For \(0<\|v\|_\infty\le B\), each monomial in \eqref{eq:tail-integer} has total exponent \(\sum_j(v_j^++v_j^-)=\sum_j|v_j|\). For every such embedding,
\begin{align}
 |\iota(h_v)|&\le|\iota(U_v)|+|\iota(W_v)|
       \le2H_\infty^{\sum_j|v_j|}\le2H_\infty^{rB},\notag\\
 \log|N_{K/\Q}(h_v)|
       &=\sum_{\iota:K\hookrightarrow\C}\log|\iota(h_v)|
       \le d(\log2+rB\log H_\infty).
 \label{eq:tail-height}
\end{align}
Here \(|N_{K/\Q}(h_v)|=\Nm(h_v\OK)\) \cite[Ch.~2 and Props.~4.1--4.2]{MilneANT}.

For \(\mathcal V_B=\{v\in\Z^r:0<\|v\|_\infty\le B\}\), we have
\[
 |\mathcal V_B|=(2B+1)^r-1\le3^r B^r .
\]
Every counted \(\p\notin S_{\rm frac}\) divides at least one principal ideal \((h_v)\) with \(v\in\mathcal V_B\). All these ideals are nonzero. Counting each prime once, ideal factorization and multiplicativity of the norm therefore give, by \eqref{eq:tail-height} and \(B\ge1\),
\begin{align}
 \sum_{\substack{\p\notin S_{\rm frac}\ \mathrm{good}\\|\Gamma_\p|\le T}}\log\Nm\p
 &\le\log\Nm\!\left(\prod_{v\in \mathcal V_B}(h_v)\right)
   =\sum_{v\in \mathcal V_B}\log|N_{K/\Q}(h_v)| \notag\\
 &\le 3^r d(\log2+r\log H_\infty)\,B^{r+1}.
 \label{eq:tail-norm}
\end{align}
Dividing by \(\log2\), adding \(|S_{\rm frac}|\), and substituting \(B\le2T^{1/r}\) shows that a permissible coefficient of \(T^{1+1/r}\) is
\[
 |S_{\rm frac}|+\frac{2^{r+1}3^r d\,(\log2+r\log H_\infty)}{\log2}.
\]
It depends only on \(K,\Gamma\) and the choices fixed once for them. In particular \eqref{eq:tail-norm} counts distinct prime ideals separately, also when several lie over the same rational prime or a residue degree exceeds one.

Finally \(\Nm\p\le X\) and \(I_\p>T_0\) give
\[
 |\Gamma_\p|=\frac{\Nm\p-1}{I_\p}
    <\frac{X}{T_0}.
\]
Since \(T=X/T_0\ge1\), the first part bounds the number of all such primes by \(O_{K,\Gamma}((X/T_0)^{1+1/r})\), which proves \eqref{eq:tail}.
\end{proof}

For a divisibility cutoff \(1\le Y\le X\), applying
\eqref{eq:tail} to dyadic ranges of the full index gives
\eqref{eq:law-large}: up to an
arbitrarily small power loss, the weighted remainder is bounded by
\(X^{\kappa_r}Y^{\sigma-\kappa_r}\). Since \(\sigma<\kappa_r\),
this decreases as \(Y\) grows and can be balanced against the
increasing small-level error. This explains the role of \(\kappa_r\)
in the rate and weight range of Theorem~\ref{thm:law}. The estimate
counts all good prime ideals unconditionally, so imposing a Frobenius
filter preserves its constant.

\section{Proof of the distribution and moment estimates}\label{sec:law}
We prove Theorem~\ref{thm:law} by combining Lemmas~\ref{lem:levels}--\ref{lem:tail} with the degree bound for the algebraic coefficients. Balancing the three errors in truncated Möbius inversion determines the cutoff and the power saving. We then deduce Corollary~\ref{cor:mom} and give an example over \(\Q\).

\subsection{Möbius inversion and the three errors}
We truncate Möbius inversion \cite[Ch.~2]{Apostol1976} at the full level \(n=tv\), then sum over the exact indices \(t\). The cutoff is chosen before normalization by \(\pi_K(X)\).

\begin{proof}[Proof of Theorem~\ref{thm:law}]
Fix \(X\) with \(\pi_K(X)>0\). If \(I,t\) are positive integers, then
\begin{equation}
 \mathbf1_{\{I=t\}}=\sum_{tv\mid I}\mu(v),\qquad
 \pi_K(X) P_{X,C}(t)=\sum_{v\ge1}\mu(v)A_{tv}(X).
 \label{eq:law-invert}
\end{equation}
The second identity sums the first over \(\mathcal P_C(X)\), and its sum is finite since \(tv\mid I_\p\) implies \(tv\le I_\p<X\).

The hypotheses imply \(r\ge2\) and \(0\le\sigma<\sigma_*<1<\kappa_r\), hence \(\sigma<r\). Thus \eqref{eq:abs} applies with weight \(t^\sigma\). Define the nonnegative coefficient
\begin{equation}
 w_\sigma(n)=\sum_{t\mid n}t^\sigma|\mu(n/t)|
 =n^\sigma\prod_{\ell\mid n}(1+\ell^{-\sigma})\le n^\sigma\tau(n).
 \label{eq:law-divisor-weight}
\end{equation}
The product follows on writing \(v=n/t\) and summing \(|\mu(v)|v^{-\sigma}\) over \(v\mid n\).

For a real cutoff \(1\le Y\le X\) and each fixed \(t\ge1\), split \(\pi_K(X)(P_{X,C}(t)-D_C(t))\) at \(tv=Y\) as
\begin{align*}
 &\sum_{tv\le Y}\mu(v)\{A_{tv}(X)-\pi_K(X) b_C(tv)\}
   +\sum_{tv>Y}\mu(v)A_{tv}(X)
   -\pi_K(X)\sum_{tv>Y}\mu(v)b_C(tv).
\end{align*}
Take absolute values, multiply by \(t^\sigma\), and sum over \(t\). Regrouping the nonnegative terms by \(n=tv\) gives the inner sum \(w_\sigma(n)\) over \(t\mid n\), hence
\begin{align}
 \pi_K(X)\sum_{t\ge1}t^\sigma|P_{X,C}(t)-D_C(t)|
 &\le \underbrace{\sum_{n\le Y}w_\sigma(n)|A_n(X)-\pi_K(X) b_C(n)|}_{\mathcal E_1}
      +\underbrace{\sum_{n>Y}w_\sigma(n)A_n(X)}_{\mathcal E_2}\notag\\[-1pt]
 &\hspace{1.5em}+\underbrace{\pi_K(X)\sum_{n>Y}w_\sigma(n)b_C(n)}_{\mathcal E_3}.
 \label{eq:three}
\end{align}

For \(\mathcal E_1\), fix \(\lambda>0\) and \(C_\lambda\) such that \(\tau(n)\le C_\lambda n^\lambda\), as in \eqref{eq:model-divisors}. Lemma~\ref{lem:levels} applies uniformly for \(n\le Y\le X\), so \eqref{eq:law-divisor-weight} gives
\begin{equation}
 \mathcal E_1\ll_{K,F,\Gamma,\theta,\lambda}
  X^{\theta+\lambda}\sum_{n\le Y}n^{\sigma+\lambda}
 \le X^{\theta+\lambda}Y^{1+\sigma+\lambda}
 \le X^{\theta+2\lambda}Y^{1+\sigma}.
 \label{eq:law-small}
\end{equation}

To estimate \(\mathcal E_2\), we group all omitted divisors by the prime at which they occur. Insert \(A_n(X)=\sum_{\p\in\mathcal P_C(X)}\ind_{n\mid I_\p}\). The sums are finite because \(I_\p<X\). Interchanging them gives
\begin{equation}
 \mathcal E_2=\sum_{\p\in\mathcal P_C(X)}
       \sum_{\substack{n\mid I_\p\\ n>Y}} w_\sigma(n).
 \label{eq:law-reorder}
\end{equation}
For a fixed prime write \(I=I_\p\). For \(I\le Y\) the inner sum is empty. For \(I>Y\), use the multiplicative inequality \(\sum_{n\mid I}\tau(n)\le\tau(I)^2\). Since \(n^\sigma\le I^\sigma\) for \(n\mid I\) and \(I<X\), we obtain
\begin{equation}
 \sum_{\substack{n\mid I\\n>Y}} w_\sigma(n)
 \le I^\sigma\sum_{n\mid I}\tau(n)
 \le I^\sigma\tau(I)^2
 \le C_\lambda^2X^{2\lambda}I^\sigma .
 \label{eq:law-divisor-tail}
\end{equation}
Partition the primes with \(I_\p>Y\) into dyadic bands \(Y_j<I_\p\le2Y_j\), where \(Y_j=2^jY\), \(j\ge0\). A nonempty band has \(Y_j<X\), and Lemma~\ref{lem:tail} bounds its size by \(c_{K,\Gamma}(X/Y_j)^{\kappa_r}\), with \(c_{K,\Gamma}\) depending only on \(K,\Gamma\). Since \(I_\p^\sigma\le(2Y_j)^\sigma\) in that band, including all good primes gives
\begin{align}
 \mathcal E_2
 &\le C_\lambda^2 X^{2\lambda}
       \sum_{\substack{\p\ \mathrm{good},\,\Nm\p\le X\\ I_\p>Y}} I_\p^\sigma\notag\\
 &\le c_{K,\Gamma} C_\lambda^2 2^\sigma X^{\kappa_r+2\lambda}
     Y^{\sigma-\kappa_r}\sum_{j\ge0}2^{j(\sigma-\kappa_r)}
 =\frac{c_{K,\Gamma} C_\lambda^2 2^\sigma}{1-2^{\sigma-\kappa_r}}
      X^{\kappa_r+2\lambda}Y^{\sigma-\kappa_r}.
 \label{eq:law-large}
\end{align}
Here \(2^{\sigma-\kappa_r}<1\). Taking bands of the full index bounds the combined contribution of every omitted divisor of each prime, whatever the absolute residue degree of the prime.

For \(\mathcal E_3\), we sum the bound on the algebraic coefficients beyond the cutoff. Equation~\eqref{eq:degree} gives \(b_C(n)\le c_1/(\varphi(n)n^r)\). By Section~\ref{sec:model}, \(n/\varphi(n)\le\tau(n)\). Applying these inequalities and \eqref{eq:law-divisor-weight} gives
\[
 w_\sigma(n)b_C(n)
 \le c_1 n^{-1-r+\sigma}\tau(n)^2
 \le c_1 C_\lambda^2 n^{-1-r+\sigma+2\lambda}.
\]
Take \(2\lambda<r-\sigma\). Summing this majorant over \(n>Y\) gives \(O_{K,\Gamma,\sigma,\lambda}(Y^{\sigma-r+2\lambda})\). Using \(\pi_K(X)\le[K:\Q]X\) and \(Y^{2\lambda}\le X^{2\lambda}\), we obtain
\begin{equation}
 \mathcal E_3\ll_{K,\Gamma,\sigma,\lambda}
 X Y^{\sigma-r+2\lambda}\le X^{1+2\lambda}Y^{\sigma-r}.
 \label{eq:law-model-tail}
\end{equation}

We now choose the cutoff by balancing the three errors. Given \(\eta>0\), take \(\lambda=\min\{\eta/4,(r-\sigma)/4\}\). Then \(2\lambda\le\eta\) and \(2\lambda<r-\sigma\). Inserting \eqref{eq:law-small}, \eqref{eq:law-large} and \eqref{eq:law-model-tail} into \eqref{eq:three} gives
\begin{align}
 \pi_K(X)\sum_{t\ge1}t^\sigma|P_{X,C}(t)-D_C(t)|
 \ll_{K,F,\Gamma,\theta,\sigma,\eta}
 X^\eta\big( X^\theta Y^{1+\sigma}+X^{\kappa_r} Y^{\sigma-\kappa_r}
                    +X Y^{\sigma-r}\big).
 \label{eq:balance}
\end{align}
At \(Y=X^u\), the three exponents inside the parentheses are respectively
\begin{equation}
 e_1=\theta+u+u\sigma,\qquad
 e_2=\kappa_r(1-u)+u\sigma,\qquad e_3=1-ru+u\sigma.
 \label{eq:law-powers}
\end{equation}
The first increases with \(u\) and the second decreases since \(\sigma<\kappa_r\). Equating them cancels the common \(u\sigma\) and gives
\[
 \theta+u=\kappa_r(1-u),\qquad
 (1+\kappa_r)u=\kappa_r-\theta,\qquad
 u=\frac{\kappa_r-\theta}{1+\kappa_r}=\frac{r+1-r\theta}{2r+1}.
\]
This choice lies in \((0,1)\) since \(0\le\theta<1<\kappa_r\). Direct substitution yields
\[
 1-\theta-u=\frac{(2r+1)(1-\theta)-(r+1-r\theta)}{2r+1}
           =\frac{r-(r+1)\theta}{2r+1}=\dd.
\]
Consequently \(e_1=e_2=1-\dd+u\sigma\). To compare \(e_3\), write \(1-\dd=\kappa_r(1-u)\), so that \(\dd=\kappa_r u-1/r\). Thus
\begin{equation}
 e_1-e_3=ru-\dd=(r-\kappa_r)u+1/r>0,
 \label{eq:law-third-gap}
\end{equation}
since \(r-\kappa_r=r-1-1/r\ge1/2\) for \(r\ge2\). Thus \(e_3\) is strictly smaller at the crossing. The monotonicity of \(e_1,e_2\) then shows that this crossing minimizes the maximum of all three exponents. The right side of \eqref{eq:balance} is therefore \(O_{K,F,\Gamma,\theta,\sigma,\eta}(X^{1-\dd+u\sigma+\eta})\).

Since \(\theta<1\), \eqref{eq:level-log} at \(n=1\) with the full filter gives \(\pi_K(X)\sim\Li(X)\sim X/\log X\). Divide the preceding bound by \(\pi_K(X)\) and take \(\eta=\eps/2\). The remaining factor \(\log X\ll_\eps X^{\eps/2}\) proves \eqref{eq:law}, uniformly in \(C\). Taking \(\eps=(\dd-u\sigma)/2>0\), for example, gives the saving
\[
 c=\frac{\dd-u\sigma}{2}
   =\frac{r-(r+1)\theta-(r+1-r\theta)\sigma}{2(2r+1)}.
 \qedhere
\]
\end{proof}

For the test-function interpretation, put \(a_t=P_{X,C}(t)-D_C(t)\). The finite empirical support and \eqref{eq:abs} ensure that \(\sum_t t^\sigma|a_t|<\infty\). For test functions \(\Phi:\N\to\C\), the triangle inequality gives the upper bound in
\begin{equation}
 \sup_{\Phi:\,|\Phi(t)|\le t^\sigma\ \forall t}
   \left|\sum_{t\ge1} \Phi(t)a_t\right|
   =\sum_{t\ge1}t^\sigma|a_t|.
 \label{eq:law-dual}
\end{equation}
Since \(a_t\) is real, \(\Phi(t)=t^\sigma\operatorname{sgn}(a_t)\) attains the supremum even among complex-valued functions. It may depend on \(X,C\). Thus \(\sigma=0\) controls the discrepancy on every set \(S_X\subseteq\N\), uniformly over such choices. For \(0<s<\sigma_*\), the choice \(\sigma=s\), \(\Phi(t)=t^s\) gives the moment discrepancy used below.

\subsection{The moment constant and an example}
We first identify the model moment \(M_{s,C}\) for \(0<s<r\) and bound it uniformly in \(C\), without a zero hypothesis. We then prove the empirical estimate of Corollary~\ref{cor:mom} for \(0<s<\sigma_*\) using Theorem~\ref{thm:law}. A group of rank two over \(\Q\) illustrates the constant and the error under GRH.

\begin{proof}[Proof of Corollary~\ref{cor:mom}]
For \(s>0\), expanding the Euler factors and writing \(k=d/e\) in the divisor sum gives
\begin{align}
 J_s(n)
 &=n^s\prod_{\ell\mid n}(1-\ell^{-s})
   =\sum_{e\mid n}\mu(e)(n/e)^s,\notag\\
 \sum_{d\mid n}J_s(d)
 &=\sum_{d\mid n}\sum_{e\mid d}\mu(e)(d/e)^s
   =\sum_{k\mid n}k^s\sum_{e\mid n/k}\mu(e)=n^s.
 \label{eq:law-jordan}
\end{align}
For \(0<s<r\), \eqref{eq:abs} justifies regrouping the signed double sum over \((t,v)\). Grouping by \(n=tv\) and applying \eqref{eq:law-jordan} gives
\begin{align*}
 \sum_{t\ge1}t^sD_C(t)
 &=\sum_{t,v\ge1}t^s\mu(v)b_C(tv)
   =\sum_{n\ge1}b_C(n)\sum_{t\mid n}t^s\mu(n/t)\\
 &=\sum_{n\ge1}b_C(n)J_s(n)=M_{s,C}.
\end{align*}
Using \(J_s(1)=1\), \(0<J_s(n)\le n^s\) and \(0\le b_C(n)\le1/k_n\), we obtain
\begin{equation}
 \frac{|C|}{|G_F|}=b_C(1)\le M_{s,C}
       \le\sum_{n\ge1}\frac{n^s}{k_n}<\infty.
 \label{eq:law-uniform-moment}
\end{equation}
Indeed, choose \(0<\lambda<r-s\). Equations \eqref{eq:degree} and
\eqref{eq:model-divisors} give
\[
 \frac{n^s}{k_n}\ll_{K,\Gamma}\frac{n^s}{\varphi(n)n^r}
 = n^{s-r-1}\frac{n}{\varphi(n)}
 \ll_{K,\Gamma,\lambda} n^{-1-(r-s-\lambda)}.
\]
This majorant is summable and independent of \(C\). In particular
\(M_{s,C}>0\) for nonempty \(C\), while the empty filter gives
\(M_{s,C}=S_{s,C}(X)=0\).

Now assume the hypotheses of Theorem~\ref{thm:law} and take \(0<s<\sigma_*\).
By definition \(\sum_t t^sP_{X,C}(t)=S_{s,C}(X)/\pi_K(X)\). Apply \eqref{eq:law-dual} with \(\Phi(t)=t^s\) and
\(\sigma=s\). After multiplication by \(\pi_K(X)\ll_K X\), Theorem~\ref{thm:law} gives
\[
 S_{s,C}(X)=M_{s,C}\pi_K(X)+O_{K,F,\Gamma,\theta,s,\eps}
      (X^{1-\dd+us+\eps}).
\]
Lemma~\ref{lem:levels}, at level one with the full filter, gives \(\pi_K(X)=\Li(X)+O_{K,F,\Gamma,\theta,\eps}(X^{\theta+\eps})\). The upper bound in \eqref{eq:law-uniform-moment} makes the error from replacing \(M_{s,C}\pi_K(X)\) by \(M_{s,C}\Li(X)\) uniform in \(C\). Since \(1-\dd+us=\theta+u(1+s)>\theta\), this error is absorbed in \eqref{eq:mom}.

For nonempty \(C\), the lower bound \(M_{s,C}\ge1/|G_F|\) and \(\Li(X)\asymp X/\log X\) give the relative error \(O_{K,F,\Gamma,\theta,s,\eps}(X^{-\dd+us+\eps}\log X)\). Choosing \(0<\eps<\dd-us\), possible precisely for \(s<\sigma_*\), proves the relative asymptotic.

Under GRH, substituting \(\theta=1/2\) gives \(u=(r+2)/(2(2r+1))\), \(\dd=(r-1)/(2(2r+1))\), and hence \(\sigma_*=(r-1)/(r+2)\).
\end{proof}

Take \(K=F=\Q\), \(C=\{1\}\), and \(\Gamma=\langle2,3\rangle\). The valuations at \(2\) and \(3\) give rank two and independent square classes, so \(K_2=\Q(\sqrt2,\sqrt3)\) has degree four. Since \(F=K\), all the level coefficients are \(b_C(n)=1/k_n\), in particular \(b_C(2)=1/4\). The \(n=1,2\) terms give
\[
 M_{s,C}\ge1+\frac{2^s-1}{4}>1\qquad(0<s<2).
\]
The field degree and this lower bound are unconditional. Under GRH for the division fields, \(u=2/5\), \(\dd=1/10\), and the empirical moment estimate holds for \(0<s<1/4\). At \(s=1/8\), the power saving is \(1/20\), up to the arbitrarily small loss, and \eqref{eq:mom} reads
\[
 S_{1/8,C}(X)=M_{1/8,C}\Li(X)+O_\eps(X^{19/20+\eps}).
\]

\section{The contribution of higher-degree prime ideals}\label{sec:obstruction}
We prove the bounds for higher-degree primes in Theorem~\ref{thm:obstruction}, study the two Gaussian examples, and refine their moment coefficients after separating the degree-one contribution to the first moment.

The comparison in this section uses the ordinary Chebotarev density theorem
\cite[\S1, (1.1)]{LagariasOdlyzko1977} for the single extension \(K/\Q\).
The same theorem for the trivial extension \(K/K\) gives
\(\pi_K(X)\sim\Li(X)\sim X/\log X\). Both inputs are unconditional.

\begin{proof}[Proof of the growth bound and the elementary tail bound in Theorem~\ref{thm:obstruction}]
Put \(d=[K:\Q]=|G|\). For a rational prime \(p\) unramified in \(K\),
\(\Frob_p\) denotes its arithmetic Frobenius conjugacy class in \(G\).
Fix a conjugacy class \(U\) whose elements have order \(f>1\), and put
\(\alpha_U=|U|/d\). Let \(\pi_U(Y)\) count the rational primes
\(p\le Y\) with \(\Frob_p=U\), omitting ramified primes and the rational
primes below a prime ideal of bad reduction for \(\Gamma\).
By Chebotarev, \(\pi_U(Y)\sim\alpha_U Y/\log Y\), whence
\begin{equation}
 \pi_U(Y)-\pi_U(Y/2)=
 \bigl(\alpha_U/2+o(1)\bigr)\frac{Y}{\log Y}
 \qquad (Y\to\infty).
 \label{eq:obstruction-block}
\end{equation}

Each such \(p\) has \(d/f\) primes \(\p\) above it, all of norm \(p^f\). Since the generators are rational, \(\Gamma_\p\subseteq\F_p^\times\). Hence
\begin{equation}
 I_\p=\frac{p^f-1}{p-1}I_p^\Q
 \ \ge\ \frac{p^f-1}{p-1}=1+p+\cdots+p^{f-1}\ \ge\ p^{f-1}.
 \label{eq:localindex}
\end{equation}
Take \(Y=X^{1/f}\). When \(Y/2<p\le Y\) all the ideals just counted have
norm at most \(X\). For \(s>0\), \eqref{eq:obstruction-block} gives
\begin{align*}
 S_s(X)
 &\ge \frac{d}{f}\bigl(\pi_U(Y)-\pi_U(Y/2)\bigr)(Y/2)^{(f-1)s}\\
 &\gg_{K,\Gamma,s,f}
       \frac{Y^{\,1+(f-1)s}}{\log Y}
 = f\,\frac{X^{(1+(f-1)s)/f}}{\log X}.
\end{align*}
This proves \eqref{eq:resdeglower} for each of the finitely many possible
orders \(f>1\).

To obtain the coefficient at \(s=1\), write \(\sum^U_{p\le Y}\) for
the sum over the primes counted by \(\pi_U\). Partial summation, with
\(\pi_U(2^-)=0\), gives
\[
 \sum_{p\le Y}^{U}p^{f-1}
 =Y^{f-1}\pi_U(Y)-(f-1)\int_2^Y t^{f-2}\pi_U(t)\,dt .
\]
Using \(\pi_U(t)\sim\alpha_U t/\log t\) and \(\int_2^Yt^{f-1}\,dt/\log t\sim Y^f/(f\log Y)\) (see the proof of Lemma~\ref{lem:refined-weights} with \(\beta=f-1\)), we obtain
\begin{equation}
 \sum_{p\le Y}^{U}p^{f-1}
 =\biggl(\alpha_U-\frac{(f-1)\alpha_U}{f}+o(1)\biggr)\frac{Y^f}{\log Y}
 \ \sim\ \frac{\alpha_UY^f}{f\log Y}.
 \label{eq:primesweights}
\end{equation}

For fixed \(T\ge1\), omitting \(p^{f-1}\le T\) costs \(O_{T,f}(1)\). Each remaining \(p\) gives \(d/f\) ideals with \(I_\p>T\).
Let \(\mathcal H_U(X)\) consist of all prime ideals above the primes counted
by \(\pi_U(X^{1/f})\). Combining
\eqref{eq:localindex} and \eqref{eq:primesweights} with
\(f\log(X^{1/f})=\log X\) and \(\pi_K(X)\sim X/\log X\) gives
\begin{align}
 \liminf_{X\to\infty}
 \frac{1}{\pi_K(X)}
 \sum_{\substack{\p\in\mathcal H_U(X)\\ I_\p>T}} I_\p
 &\ge
 \lim_{X\to\infty}\frac{d}{f}\,
     \frac{\alpha_U X}{f\log(X^{1/f})\,\pi_K(X)}
 =\frac{d\alpha_U}{f}=\frac{|U|}{f}. \label{eq:class-tail}
\end{align}
Different classes give disjoint sets of ideals. There are finitely many
classes, so the lower limit of their sum is at least the sum of the lower
limits. With \(g_U\) any representative of \(U\), we obtain, for every fixed \(T\),
\begin{equation}
 \liminf_{X\to\infty}\sum_{t>T}tP_X(t)
 \ \ge\
 \sum_{U\ne\{1\}}\frac{|U|}{\ord(g_U)}
 =\sum_{\substack{g\in G\\g\ne1}}\frac1{\ord(g)}
 =c_K. \label{eq:escaping-tail}
\end{equation}
Every term used for this lower bound comes from an ideal of absolute
degree greater than one.

Let \(\nu\) be a nonnegative measure with \(\sum_t t\nu(t)<\infty\).
Fix \(\sigma\ge1\). Since \(t^{\sigma-1}\ge T^{\sigma-1}\) for \(t>T\),
\begin{align*}
 V_\sigma(X,\nu)
 &\ge T^{\sigma-1}\sum_{t>T}t|P_X(t)-\nu(t)|\\
 &\ge T^{\sigma-1}\left(\sum_{t>T}tP_X(t)-\sum_{t>T}t\nu(t)\right).
\end{align*}
At fixed \(T\), \eqref{eq:escaping-tail} now implies
\[
 \liminf_{X\to\infty}V_\sigma(X,\nu)
 \ge T^{\sigma-1}\left(c_K-\sum_{t>T}t\nu(t)\right).
\]
The parenthesis tends to \(c_K>0\) as \(T\to\infty\). At \(\sigma=1\)
this gives the lower bound \(c_K\). For \(\sigma>1\)
the right-hand side tends to \(+\infty\), proving the divergence in
\eqref{eq:boundary}.
\end{proof}

The ideals used in this proof have relative density zero among all prime
ideals, yet their indices grow fast enough to prevent the first-moment
tails from vanishing. Thus a contribution invisible to fixed-index
frequencies can persist in the mean. The coefficient \(c_K\) uses only
\(I_p^\Q\ge1\) in \eqref{eq:localindex} and depends solely on the
splitting types in \(K/\Q\). Retaining \(I_p^\Q\) and applying
Chebotarev at each fixed divisibility level gives
\(c_K^\sharp(\Gamma)\) in Theorem~\ref{thm:refined-tail}. That argument
also proves the strict improvement and the dependence on the rank,
completing Theorem~\ref{thm:obstruction}.

\subsection{Two groups over the Gaussian field}\label{sec:gaussian-examples}
The two examples impose different constraints on the reduced subgroup.
For rational generators it lies in the prime field. For the second
group it lies in the kernel of the residue-field norm, even though
the generators generate \(K\) as a field. Thus the latter obstruction
also occurs for a group that is not contained in a proper subfield.

In \(K=\Q(i)\), each \(p\equiv3\pmod4\) yields one inert ideal \((p)=p\Z[i]\) of norm \(p^2\), with Frobenius equal to complex conjugation. The number of these ideals up to norm \(X\) is asymptotic to \(\sqrt X/(2\log\sqrt X)=o(\pi_K(X))\).

\paragraph{Rational generators.}
For \(\Gamma=\langle2,3,5\rangle\), the valuations at \(2,3,5\) give rank three, and the bad ideals are precisely those above these primes. An inert
prime \(p\equiv3\pmod4\) is good here except for \(p=3\). Since \(\Gamma_{(p)}\subseteq\F_p^\times\), its index in \(\F_{p^2}^\times\) is \(I_{(p)}=(p+1)I_p^\Q\).
By \eqref{eq:resdeglower} with \(f=2\),
\begin{equation}
 \frac{S_s(X)}{\pi_K(X)}
 \gg_{s} X^{(s-1)/2}.
 \label{eq:gaussian-growth}
\end{equation}
Thus every normalized moment with \(s>1\) tends to infinity. In particular
\(S_2(X)\gg X^{3/2}/\log X\), whereas \eqref{eq:ambrose} would give a
constant times \(\Li(X)\) since \(2<3\). At \(s=1\) the nonidentity
element has order two, yielding \(c_K=1/2\) in \eqref{eq:escaping-tail}.

\paragraph{A field-generating group of norm one.}
We use three elements of norm one whose group generates \(K\) over \(\Q\). Set
\[
 \varpi_1=2+i,\qquad \varpi_2=3+2i,\qquad \varpi_3=4+i,\qquad
 g_j=\frac{\varpi_j}{\overline{\varpi_j}},\qquad
 \Gamma=\langle g_1,g_2,g_3\rangle .
\]
Write \(q_j=\varpi_j\overline{\varpi_j}\), so \((q_1,q_2,q_3)=(5,13,17)\).
The three distinct rational primes \(q_j\) split in \(\Z[i]\), giving six distinct prime ideals with factorizations
\[
 (q_j)=(\varpi_j)(\bar\varpi_j),\qquad
 (g_j)=(\varpi_j)(\bar\varpi_j)^{-1}.
\]
It follows that \(v_{(\varpi_k)}(g_j)=\delta_{kj}\) and
\(v_{(\bar\varpi_k)}(g_j)=-\delta_{kj}\), so the \(g_j\) are multiplicatively independent. The equalities
\(g_1=(2+i)^2/5=(3+4i)/5\) and \(i=(5g_1-3)/4\) prove \(\Q(g_1)=K\).

All inert \(p\equiv3\pmod4\) are good for this group because its bad prime ideals lie over \(5,13,17\). At such a prime, conjugation induces \(z\mapsto z^p\) on \(\F_{p^2}\), so the reductions lie in the kernel of the norm \(z\mapsto z^{p+1}\), of order \(p+1\) \cite[Ch.~4 and Exercise~A-24]{MilneFT}. Hence \(\#\Gamma_{(p)}\mid p+1\) and \(p-1\mid I_{(p)}\).
The same local divisibility for norm-one units in real quadratic fields
appears in \cite{IshikawaKitaoka1998} and in
\cite[p.~167]{ChenKitaokaYu2000}.

Using \(p-1\ge p/2\) in the dyadic-block argument gives
\eqref{eq:gaussian-growth} for this group as well. For the first moment, take \(U\) to be the class of complex conjugation. Then \(\alpha_U=1/2\), and \eqref{eq:primesweights} gives
\[
 \sum_{p\le Y}^U(p-1)
 =\sum_{p\le Y}^U p - \pi_U(Y)
 \sim \frac{Y^2}{4\log Y},
 \qquad \pi_U(Y)=O(Y/\log Y).
\]
Removing \(p\le T+1\) costs \(O_T(1)\) and ensures \(I_{(p)}>T\).
At \(Y=\sqrt X\), one has \(Y^2/(4\log Y)=X/(2\log X)\). Division by \(\pi_K(X)\sim X/\log X\) gives the coefficient \(1/2\) for this lower bound on every fixed first-moment tail. The final inequality in the proof of
Theorem~\ref{thm:obstruction} therefore applies also to this group.
It gives a lower bound \(1/2\) at weight one and divergence of the
discrepancy for every \(\sigma>1\). The stronger bound
\(M_1/2\ge251/432\) will be proved for these generators in
Proposition~\ref{prop:norm-tail}, Section~\ref{sec:norm-one}, by
retaining the index inside the norm kernel.

\paragraph{An elementary lower bound for both second moments.}
For either group let \(\pi_{\rm in}(Y)\) count its good inert rational primes
up to \(Y\). Then \(\pi_{\rm in}(Y)\sim Y/(2\log Y)\), and each such \(p\) gives
one ideal of norm \(p^2\) with \(I_{(p)}\ge p-1\). Sums marked
\({\rm in}\) below run over these primes. Partial summation gives
\begin{align*}
 \sum_{p\le Y}^{\rm in}p^2
 &=Y^2 \pi_{\rm in}(Y)-2\int_2^Y t\pi_{\rm in}(t)\,dt\\
 &=\left(\frac12-\frac13+o(1)\right)\frac{Y^3}{\log Y}.
\end{align*}
Moreover,
\[
 0\le \sum_{p\le Y}^{\rm in}\bigl(p^2-(p-1)^2\bigr)
 \le 2Y \pi_{\rm in}(Y)=O(Y^2/\log Y).
\]
With \(Y=\sqrt X\), one has \(Y^3/\log Y=2X^{3/2}/\log X\). Hence
\[
 S_2(X)\ge\sum_{p\le\sqrt X}^{\rm in}(p-1)^2
  =\left(\frac13+o(1)\right)\frac{X^{3/2}}{\log X}.
\]
Thus \(1/3\) is a lower bound for the normalized lower limit of the
full second moment. The refinements are proved in
Corollary~\ref{cor:gauss-refined} and Proposition~\ref{prop:norm-tail}
below. Retaining three divisibility levels will give \(329/648\)
for both groups, and summing all levels will give the stronger
coefficient for the rational group.

\subsection{The first-moment coefficient and comparison with Ambrose}\label{sec:moment-floor}
We first obtain an unconditional lower bound for the degree-one part
of the mean from the fixed-level divisibility densities. We then
combine it with the higher-degree contribution and compare the
resulting growth with Ambrose's proposed scales. For the degree-one
estimate, take any number field \(K\), any fixed group
\(\Gamma\subset K^\times\) of rank \(r>1\), and the unrestricted
filter. By Corollary~\ref{cor:mom} with \(s=1\), the model coefficient is
\[
 M_1=\sum_{n\ge1}\varphi(n)b(n)=\sum_{t\ge1}tD(t).
\]

We apply the positive divisor truncation used over the rational primes
by Felix \cite[\S7.4, pp.~120--121]{FelixThesis2011} to the prime ideals
of absolute degree one. Write \(S^{(1)}_s(X)\) for the part of \(S_s(X)\) over these ideals. For \(B\ge1\), each admissible prime satisfies
\(I_\p=\sum_{n\mid I_\p}\varphi(n)
\ge\sum_{n\le B,\,n\mid I_\p}\varphi(n)\).
Let \(A_n^{(1)}(X)\) count the primes in \(A_n(X)\) of absolute degree one.
A prime ideal of higher degree and norm at most \(X\) lies over a
rational prime at most \(\sqrt X\). Since \(d=[K:\Q]\), at most \(d\) prime ideals lie above each rational prime. Hence
\(0\le A_n(X)-A_n^{(1)}(X)\le d\sqrt X\).
For each \emph{fixed} \(n\), ordinary Chebotarev applied to \(K_n/K\)
and the splitting criterion \eqref{eq:split} give
\(A_n(X)/\pi_K(X)\to b(n)\). Removing higher degrees changes this ratio by at most \(d\sqrt X/\pi_K(X)=O_K(\log X/\sqrt X)\), which tends to zero. Interchanging the finite sums over \(n\le B\) and degree-one ideals now gives
\[
 \liminf_{X\to\infty}\frac{S^{(1)}_1(X)}{\pi_K(X)}
 \ \ge\ \lim_{X\to\infty}\sum_{n\le B}
        \varphi(n)\frac{A_n^{(1)}(X)}{\pi_K(X)}
 =\sum_{n\le B}\varphi(n)b(n).
\]
The left side is independent of \(B\). Positivity and convergence
of the model series therefore give
\[
 \liminf_{X\to\infty}\frac{S^{(1)}_1(X)}{\pi_K(X)}\ge M_1.
\]
The argument takes limits only at fixed divisibility levels. Pointwise
convergence \(P_X(t)\to D(t)\) for every \(t\) would be an additional
hypothesis; already \(t=1\) is an Artin-type primitive-generation
question.

Now impose the hypotheses of Theorem~\ref{thm:obstruction}, including
rational generators. The sum \(S_1(X)\) contains the degree-one
contribution and the disjoint higher-degree tail above any fixed
cutoff. The strengthened tail bound will be proved in
Theorem~\ref{thm:refined-tail}, Section~\ref{sec:refined}, using only
fixed-level Chebotarev counts. Combining that bound with the estimate
just proved gives
\begin{equation}
 \liminf_{X\to\infty}\frac{S_1(X)}{\pi_K(X)}
 \ \ge\ M_1+c_K^\sharp(\Gamma) \qquad(r>1).
 \label{eq:first-moment-floor}
\end{equation}
For the Gaussian norm-one group, the separate splitting criterion
proved in Proposition~\ref{prop:norm-tail},
Section~\ref{sec:norm-one}, will instead give \(3M_1/2\).

Ambrose defines \(P_C(L/K)\) as “the set of all prime ideals \(\mathfrak p\) of \(K\), unramified in \(L\), which satisfy” \(\bigl[\frac{L|K}{\mathfrak p}\bigr]\subset C\), his notation for the Frobenius condition \cite[pp.~xvii--xviii]{AmbroseThesis2014}. His bounded set is \(P_C(x,L/K)=\{\mathfrak p\in P_C(L/K):\Nm\mathfrak p\le x\}\). With good reduction imposed, his sum of \(\operatorname{ind}_\Gamma(\mathfrak p)^\kappa\) in (4.2) is exactly \(S_{s,C}(X)\) on putting \(L=F,\ x=X,\ \kappa=s\), and his rank \(\gamma=r\). Thus his formula (4.2) gives the prediction stated in \eqref{eq:ambrose}.
The reference to imaginary quadratic fields qualifies his example of the full unit group. The two fixed Gaussian groups meet his stated hypotheses \cite[\S4.2, pp.~26--27, (4.2) and n.~10]{AmbroseThesis2014}. The examples show why a degree-one heuristic requires a separate higher-degree contribution when applied to the literal sum. Section~\ref{sec:refined} gives the exact decomposition and the classwise bounds.
To compare powers for \(r>1\) and a fixed occurring degree \(f>1\), put \(b_f=1+f(r-1)\) and use
\begin{equation}
 a_f(s)-1=\frac{(f-1)(s-1)}{f},\qquad
 a_f(s)-(s-r+1)=\frac{1+f(r-1)-s}{f}.
 \label{eq:obstruction-exponents}
\end{equation}
For fixed \(b>0\), \(\Li(X^b)\sim X^b/(b\log X)\). Dividing the guaranteed scale in \eqref{eq:resdeglower} by the corresponding scale in \eqref{eq:ambrose} gives
\begin{align*}
 \frac{X^{a_f(s)}/\log X}{\Li(X)}
 &\sim X^{(f-1)(s-1)/f} &&(0<s<r),\\
 \frac{X^{a_f(s)}/\log X}{\Li(X^{s-r+1})}
 &\sim (s-r+1)X^{(b_f-s)/f} &&(s>r).
\end{align*}
At \(s=r\) the denominator is \(X\), so the ratio is \(X^{(f-1)(r-1)/f}/\log X\to\infty\). Since \(b_f-r=(f-1)(r-1)>0\), the second ratio diverges for \(r<s<b_f\), tends to a positive constant for \(s=b_f\), and tends to zero for \(s>b_f\). These are comparisons of scales. Table~\ref{tab:ambrose-obstruction} records their implications for the proposed asymptotics.

\begin{table}[!htbp]
\centering\small
\caption{Ambrose's scales and the lower bounds for the unrestricted count in Theorem~\ref{thm:obstruction} with \(r>1\).
The indicated residue degree \(f>1\) determines the threshold \(b_f=1+f(r-1)\).}\label{tab:ambrose-obstruction}
\begin{tabularx}{\linewidth}{@{}l l X@{}}
\toprule
Weight & Predicted scale & Consequence of the bounds\\
\midrule
\(0<s<1\) & \(\Li(X)\) &
The lower bound has \(a_f(s)<1\). Corollary~\ref{cor:mom} proves the predicted asymptotic in its stated conditional range.\\
\(s=1\) & \(\Li(X)\) &
If \(S_1(X)\sim\mathcal A_1\Li(X)\), then \(\mathcal A_1\ge M_1+c_K^\sharp(\Gamma)\) by \eqref{eq:first-moment-floor}.\\
\(1<s<r\) & \(\Li(X)\) &
Contradicted by \(a_f(s)>1\).\\
\(s=r\) & \(X\) &
Contradicted since \(a_f(r)>1\).\\
\(r<s<b_f\) & \(\Li(X^{s-r+1})\) &
Contradicted since \(a_f(s)>s-r+1\).\\
\(s=b_f\) & \(\Li(X^{s-r+1})\) &
Identical powers and logarithmic factors. This family gives a lower bound of the predicted order.\\
\(s>b_f\) & \(\Li(X^{s-r+1})\) &
The guaranteed lower bound has smaller order and leaves this case undecided.\\
\bottomrule
\end{tabularx}
\end{table}

If \(G\) contains elements of different orders \(>1\), taking the largest
order gives the widest interval of contradictions. At rank one,
\(b_f=1\), the heuristic predicts \(X\) at \(s=1\), and Theorem~\ref{thm:refined-tail} gives \(S_1(X)/(X/\log X)\to\infty\). This still permits growth of order \(X\). For \(s>1\)
the predicted exponent is \(s\), which exceeds \(a_f(s)\) by
\((s-1)/f\). Thus this comparison supplies no growth contradiction
at rank one. In both Gaussian rank-three examples \(f=2\), and the
growth contradiction occurs precisely on \(1<s<5\) by this argument.
Ambrose's theorems on averages over generators \cite[Theorems~6.1--6.2]{AmbroseThesis2014} and his residue-tuple averages \cite{Ambrose2014} concern a different quantifier. Our lower bounds concern each of two fixed groups. The ideals used for the
growth contradiction all have degree greater than one, so a count
restricted to absolute degree one omits them.

\FloatBarrier
\subsection{Rational generators and the higher-degree coefficient}\label{sec:refined}
Let \(K/\Q\) be finite Galois of degree \(d>1\) and let \(\Gamma\subset\Q^\times\) be fixed of positive rank \(r\). For a good rational prime \(p\) unramified in \(K\), let \(U\) be its Frobenius class and \(f=f_U\) the order of an element of \(U\). The \(d/f\) prime ideals above \(p\) have the same index. Reduction of rational elements factors through \(\F_p^\times\), so the exact local identity is
\[
 I_{\p}=(1+p+\cdots+p^{f-1})I_p^{\Q}\qquad(\p\mid p).
\]
Keep \(S^{(1)}_s(X)\) for the degree-one sum from
Section~\ref{sec:moment-floor}. For each nonidentity conjugacy class
\(U\), let \(S^{\mathrm{high}}_{s,U}(X)\) be the sum of \(I_\p^s\)
over ideals above the good unramified rational primes in \(U\) with
\(p\le X^{1/f_U}\); each such \(p\) contributes \(d/f_U\) ideals.
Writing \(\sum^U\) for these rational primes, one has
\begin{align*}
 S_s(X)&=S^{(1)}_s(X)+\sum_{U\ne\{1\}}S^{\mathrm{high}}_{s,U}(X)+O_{K,\Gamma,s}(1),\\
 S^{\mathrm{high}}_{s,U}(X)&=\frac d{f_U}\sum_{p\le X^{1/f_U}}^U
           (1+p+\cdots+p^{f_U-1})^s(I_p^\Q)^s .
\end{align*}
The bounded remainder accounts for ramified rational primes with a higher-degree ideal. This separates the two sources of growth without prescribing an asymptotic for either.

To bound the rational-prime sum in this decomposition, we need the
density of each joint Frobenius and divisibility condition and its
version with the polynomial weight \(p^{(f_U-1)s}\).
Lemma~\ref{lem:refined-density} supplies the density, and
Lemma~\ref{lem:refined-weights} converts it into a weighted prime sum.
Theorem~\ref{thm:refined-tail} then combines these inputs with positive
Jordan divisor truncation to retain the factor \((I_p^\Q)^s\).
Both inputs are unconditional: Chebotarev is applied at a fixed
divisibility level before the divisor cutoff is allowed to grow.

\begin{lemma}[Fixed joint density]\label{lem:refined-density}
Let \(U\) be a conjugacy class in \(\Gal(K/\Q)\), let \(n\ge1\),
and put \(Q_n=\Q(\mu_n,\Gamma^{1/n})\), so that \(K_n=KQ_n\)
for the rational group considered here. The density among rational
primes of the joint conditions \(\Frob_p=U\) and \(n\mid I_p^{\Q}\) is
\[
 b_U^{\Q}(n)=\frac{|U\cap\Gal(K/(K\cap Q_n))|}{[Q_n:\Q]\,[K:K\cap Q_n]} .
\]
\end{lemma}
\begin{proof}
Outside the finite set of bad primes, primes dividing \(n\), and primes ramified in \(K\), equation~\eqref{eq:split} identifies the divisibility condition with complete splitting in \(Q_n\). In the compositum \(KQ_n\), Frobenius must fix \(Q_n\) and restrict on \(K\) to an element of \(U\). Such a pair of restrictions is compatible exactly when the element of \(U\) fixes \(K\cap Q_n\), and \eqref{eq:model-fibre} gives one automorphism for each compatible pair. The denominator in Chebotarev is \([KQ_n:\Q]=[Q_n:\Q][K:K\cap Q_n]\) by \eqref{eq:model-intersection}. This gives the density among all rational primes. At \(n=1\) it is \(b_U^\Q(1)=|U|/d=:\alpha_U\). Dividing \(b_U^\Q(n)\) by \(\alpha_U\) gives the density conditional on the class \(U\).
\end{proof}

\begin{lemma}[Weighted prime sums]\label{lem:refined-weights}
If nonnegative weights \(w_p\) on the rational primes satisfy
\(\sum_{p\le y}w_p=(b+o(1))y/\log y\) with \(b\ge0\), then for each fixed \(\beta\ge0\)
\[
 \sum_{p\le y}p^\beta w_p=
 \left(\frac{b}{1+\beta}+o(1)\right)\frac{y^{1+\beta}}{\log y}.
\]
\end{lemma}
\begin{proof}
The case \(\beta=0\) is the hypothesis. For \(\beta>0\), put \(W(t)=\sum_{p\le t}w_p\). Partial summation gives
\[
 \sum_{p\le y}p^\beta w_p
 =y^\beta W(y)-\beta\int_2^y t^{\beta-1}W(t)\,dt.
\]
Differentiating \(y^{1+\beta}/((1+\beta)\log y)\) shows that it is asymptotic to \(\int_2^y t^\beta/\log t\,dt\). For any \(\varepsilon>0\), the difference \(W(t)-bt/\log t\) is at most \(\varepsilon t/\log t\) in absolute value above a fixed threshold. Its integral against \(t^{\beta-1}\) below that threshold is bounded, and the part above it is at most \(\varepsilon\int_2^y t^\beta/\log t\,dt\) in absolute value. Letting \(\varepsilon\downarrow0\), the coefficients of \(y^{1+\beta}/\log y\) in the two main terms are \(b\) and \(-\beta b/(1+\beta)\). Their sum is \(b/(1+\beta)\), also when \(b=0\).
\end{proof}

\begin{theorem}[Classwise lower bounds]\label{thm:refined-tail}
For every \(U\ne\{1\}\), \(f=f_U\), \(s>0\), and fixed index cutoff \(T\ge1\), let \(S^{\mathrm{high}}_{s,U}(X;T)\) be the part of \(S^{\mathrm{high}}_{s,U}(X)\) with \(I_\p>T\). Then
\[
 \liminf_{X\to\infty}\frac{\log X}{X^{a_f(s)}}S^{\mathrm{high}}_{s,U}(X;T)
 \ \ge\ \frac{d}{1+(f-1)s}\sum_{n\ge1}J_s(n)b_U^\Q(n).
\]
At \(s=1\) the sum over the nonidentity classes gives \(c_K^\sharp(\Gamma)\) as a lower bound for the normalized higher-degree tail. In terms of the class-conditioned model moment \(m_U=\alpha_U^{-1}\sum_{n\ge1}\varphi(n)b_U^\Q(n)\), this coefficient is \(\sum_{U\ne\{1\}}|U|m_U/f_U\).
\end{theorem}

\begin{proof}
Fix an integer \(n_{\max}\ge1\) and the cutoff \(T\). By \eqref{eq:law-jordan} and positivity,
\[
 (I_p^\Q)^s\ge\sum_{\substack{n\mid I_p^\Q\\n\le n_{\max}}}J_s(n).
\]
For \(p>T^{1/(f-1)}\) all \(d/f\) ideals have \(I_\p>T\).
With \(Y=X^{1/f}\) and \(\beta=(f-1)s\), retain \(p^\beta\)
from the geometric factor. At each fixed \(n\),
Lemma~\ref{lem:refined-density} counts the joint condition, and
Lemma~\ref{lem:refined-weights}, applied to its indicator, gives
\[
 \sum_{\substack{p\le Y\\ n\mid I_p^\Q}}^U p^\beta
 =\left(\frac{b_U^\Q(n)}{1+\beta}+o(1)\right)
   \frac{Y^{1+\beta}}{\log Y}.
\]
Insert the truncated divisor sum into \(S^{\mathrm{high}}_{s,U}(X;T)\). Both sums are finite, so the resulting lower bound is
\[
 \frac d f\sum_{n\le n_{\max}}J_s(n)
 \sum_{\substack{T^{1/(f-1)}<p\le Y\\ n\mid I_p^\Q}}^U p^\beta .
\]
Omitting the primes below the threshold changes each inner sum by \(O_{T,f,s}(1)\). Since \(Y^{1+\beta}=X^{a_f(s)}\) and \(\log X=f\log Y\), normalization multiplies \(Y^{1+\beta}/\log Y\) by \(f\). At fixed \(n_{\max}\) the classwise lower limit is therefore at least
\(\frac{d}{1+\beta}\sum_{n\le n_{\max}}J_s(n)b_U^\Q(n)\). This holds for every cutoff. Taking the supremum of these nonnegative partial sums proves the assertion, including a divergent series. The fixed-level limit precedes this supremum, so each error term may depend on its level.

For \(s=1\), \(a_f(1)=1\), \(J_1=\varphi\), and \(\pi_K(X)\sim X/\log X\). The prefactor for class \(U\) becomes \(d/f_U\). The classes are disjoint and finite in number, so the lower limit of the total is at least the sum of the classwise lower bounds. Since \(\alpha_U=|U|/d\), their sum is
\[
 \sum_{U\ne\{1\}}\frac{d}{f_U}\sum_{n\ge1}\varphi(n)b_U^\Q(n)
 =\sum_{U\ne\{1\}}\frac{d}{f_U}\alpha_U m_U
 =\sum_{U\ne\{1\}}\frac{|U|}{f_U}m_U
 =c_K^\sharp(\Gamma).
\]

When \(r>1\), Corollary~\ref{cor:mom} over \(\Q\) identifies \(\alpha_U m_U\) with the finite first moment of the filtered model. To obtain strict improvement and analyze rank one, let \(N_0=2d\,d_K\), where \(d_K\) is the absolute discriminant. For \((n,N_0)=1\), put \(\Omega_n=\Q(\mu_n)\). Any rational prime ramifying in \(K\cap\Omega_n\) would ramify in both overfields and so divide both \(d_K\) and \(n\). The intersection therefore has absolute discriminant one. Minkowski's discriminant bound gives \(K\cap\Omega_n=\Q\) \cite[Ch.~4]{MilneANT}, whence \([K\Omega_n:\Omega_n]=d\). Since \(n\) is odd, the \(n\)-th roots of each rational torsion
element \(\pm1\) lie in \(\Omega_n\). For a basis
\(g_1,\ldots,g_r\) of the free part \(\Gamma_0\), this gives
\(Q_n=\Omega_n(g_1^{1/n},\ldots,g_r^{1/n})\). An automorphism
fixing \(\Omega_n\) is determined by the multipliers on these
\(r\) roots. They give an injective homomorphism into \(\mu_n^r\),
since the automorphisms fix \(\mu_n\). Thus
\([Q_n:\Omega_n]\mid n^r\).

The degrees \(d\) and \([Q_n:\Omega_n]\) are coprime. The degree of their compositum over \(\Omega_n\) is a multiple of each by the tower formula and at most their product. It equals their product, so \([KQ_n:Q_n]=d\). As \(K/\Q\) is Galois, this last degree is \([K:K\cap Q_n]\), giving \(K\cap Q_n=\Q\). Lemma~\ref{lem:refined-density} now yields \(b_U^\Q(n)=\alpha_U/[Q_n:\Q]\). The tower bound \([Q_n:\Q]\le\varphi(n)n^r\) and positivity give
\[
 c_K^\sharp(\Gamma)
 \ge \sum_{U\ne\{1\}}\frac d{f_U}
       \sum_{(n,N_0)=1}\varphi(n)\frac{\alpha_U}{\varphi(n)n^r}
 =c_K\sum_{(n,N_0)=1}\frac1{n^r}.
\]
The terms \(n=1\) and \(n=1+N_0\) already give a sum greater than one. At \(r=1\), summing over \(n=1+kN_0\) gives at least \(N_0^{-1}\sum_{k\ge0}(k+1)^{-1}\), since \(1+kN_0\le N_0(k+1)\). For every nonidentity \(U\) the same divergent series has positive prefactor \(d\alpha_U/f_U\), so each such class has divergent first-moment tail. Subtracting \(\sum_{t>T}t\nu(t)\) and letting \(T\to\infty\) as in the proof of \eqref{eq:escaping-tail} gives the strengthened \(V_1\) bound in \eqref{eq:boundary}. This completes the coefficient and rank assertions of Theorem~\ref{thm:obstruction}.
\end{proof}

\paragraph{What would give a classwise asymptotic.}
Fix a nonidentity conjugacy class \(U\), put \(f=f_U\), and let \(s>0\). If \(\sum_{p\le y}^U(I_p^\Q)^s=(\mathcal L_{s,U}+o(1))y/\log y\) with \(0<\mathcal L_{s,U}<\infty\), Lemma~\ref{lem:refined-weights} and \((1+p+\cdots+p^{f-1})^s/p^{(f-1)s}\to1\) give
\(S^{\mathrm{high}}_{s,U}(X)\sim d\mathcal L_{s,U} X^{a_f(s)}/((1+(f-1)s)\log X)\).
Indeed, the ratio of the two weights is \((1+p^{-1}+\cdots+p^{-(f-1)})^s\), which lies between \(1\) and \(1+\varepsilon\) for all sufficiently large \(p\). The finitely many remaining terms are bounded, while the weighted sum grows because \(\mathcal L_{s,U}>0\). Corollary~\ref{cor:mom}, applied with base \(\Q\), auxiliary field \(K\), and filter \(U\), supplies the hypothesis in its conditional range, with \(\mathcal L_{s,U}=\sum_n J_s(n)b_U^\Q(n)\). Its composita are exactly \(KQ_n\). Dividing the classwise asymptotic by \(\pi_K(X)\sim X/\log X\) leaves a power \(X^{a_f(s)-1}=X^{-(1-s)(f-1)/f}\), which tends to zero for \(s<1\). Outside the conditional range the fixed-level argument alone gives a lower bound. An additive expansion with a specified error for the total also requires control of the degree-one sum to the stated precision.

\begin{corollary}[Gaussian rational generators]\label{cor:gauss-refined}
In \(K=\Q(i)\), for every rational group of rank \(r>1\),
\[
 c_K^\sharp(\Gamma)\ge \tfrac12(1-2^{-r})\zeta(r).
\]
For \(\Gamma=\langle2,3,5\rangle\) one has exactly
\[
 c_K^\sharp(\Gamma)=\frac{5887}{12000}\zeta(3)
                    =0.589709082408\ldots .
\]
Let \(U\) be the class of complex conjugation in \(K/\Q\). For this group the inert second moment satisfies
\[
 \liminf_{X\to\infty}\frac{\log X}{X^{3/2}}S^{\mathrm{high}}_{2,U}(X)
 \ \ge\ \frac23\sum_{n\ge1}J_2(n)b_U^\Q(n)
 =\frac{655\,\zeta(3)}{14\pi^4}=0.577349508443\ldots .
\]
The same lower bound holds for the full second moment \(S_2(X)\) with this normalization.
\end{corollary}
\begin{proof}
Here \(d=2\), \(d_K=4\) and \(U\) is the single nonidentity class with \(f=2\). The first bound follows from \(N_0=16\) and \(c_K=1/2\) in the preceding coprimality estimate.

For the specific group put \(Q_n=\Q(\mu_n,2^{1/n},3^{1/n},5^{1/n})\) with positive real roots. The two cyclotomic bases are \(\Omega_n=\Q(\mu_n)\) and \(\Omega_n(i)\). At a good unramified prime splitting in \(Q_n\), Frobenius restricts to the identity or conjugation on \(K=\Q(i)\). In the first case it fixes both fields and hence their compositum, while the second case gives inertness in \(K\). Subtracting the density of primes splitting completely in \(KQ_n\) from the corresponding density in \(Q_n\) therefore gives
\[
 b_U^\Q(n)=\frac1{[Q_n:\Q]}-\frac1{[KQ_n:\Q]} .
\]
If \(4\mid n\), then \(i\in Q_n\) and the difference is zero. For \(4\nmid n\), the two cyclotomic bases have degrees \(\varphi(n)\) and \(\varphi(\operatorname{lcm}(n,4))=2\varphi(n)\), respectively.

For either base \(\Omega\in\{\Omega_n,\Omega_n(i)\}\), Kummer theory \cite[v5.10, Theorem~5.30, pp.~75--76]{MilneFT} gives
the degree \([\Omega Q_n:\Omega]\) as the size of the image of
\[
 (\Z/n\Z)^3\longrightarrow\Omega^\times/(\Omega^\times)^n,\qquad
 (e_2,e_3,e_5)\longmapsto [2^{e_2}3^{e_3}5^{e_5}].
\]
Writing \(\ker_\Omega\) for its kernel gives \([\Omega Q_n:\Omega]=n^3/|\ker_\Omega|\). For a kernel vector take \(0\le e_j<n\) and write \(a=2^{e_2}3^{e_3}5^{e_5}\). One \(n\)-th root of \(a\) lies in \(\Omega\), and the others differ by elements of \(\mu_n\subset\Omega\). Thus the positive real root \(b=a^{1/n}\) belongs to \(\Omega\). As \(\Omega/\Q\) is abelian, all its subgroups are normal and the subfield \(\Q(b)\subset\mathbb R\) is Galois over \(\Q\). Every conjugate of \(b\) is consequently a real root of \(Z^n-a\). For odd \(n\) the unique real root is \(b\). It follows that \(b\in\Q\) and \(n\mid e_j\) by the valuation at each \(j=2,3,5\), so all three \(e_j\) vanish.

For \(n=2m\) with \(m\) odd, every conjugate is \(b\) or \(-b\), so \(b^2\in\Q\). As \(a=(b^2)^m\), each \(e_j\) is either \(0\) or \(m\). Write \(t\) for the product of those \(j\) with \(e_j=m\). Then \(a=t^m\) and \(b=\sqrt t\). Conversely, each such squarefree product with \(\sqrt t\in\Omega\) gives a kernel vector, including \(t=1\) for the zero vector.

For \(t=2,3,5,6,10,15,30\) the quadratic discriminants are respectively
\(8,12,5,24,40,60,120\), using \(t\) for \(t\equiv1\bmod4\) and \(4t\) otherwise. The nontrivial primitive Dirichlet character of a quadratic field has conductor equal to the absolute value of its discriminant by the conductor--discriminant formula. The character--subfield correspondence places the field in \(\Q(\mu_h)\) exactly when that primitive character induces a character modulo \(h\), equivalently when its conductor divides \(h\) \cite[Ch.~3, Theorem~3.11, p.~27]{Washington1997}. For \(n=2m\) with \(m\) odd, none of the four discriminants divisible by \(8\) divides \(4m\). Over \(\Omega_n=\Q(\mu_m)\), the possible products are \(1\) and also \(5\) if \(5\mid m\). Over \(\Omega_n(i)=\Q(\mu_{4m})\), each of these products can also be multiplied by \(3\) if \(3\mid m\). Thus the two kernel sizes are \(2^{\ind_{5\mid m}}\) and \(2^{\ind_{5\mid m}+\ind_{3\mid m}}\), respectively.

Substituting the degrees into the density difference gives, for \(4\nmid n\),
\[
 \varphi(n)b_U^\Q(n)
 =\frac{|\ker_{\Omega_n}|-\tfrac12|\ker_{\Omega_n(i)}|}{n^3}.
\]
For odd \(n\) both kernels have size one. For \(n=2m\) with \(m\) odd, the numerator vanishes when \(3\mid m\). Otherwise it is \((1+\ind_{5\mid m})/2\), and \(n^3=8m^3\). This gives
\[
 \varphi(n)b_U^\Q(n)=
 \begin{cases}
 (2n^3)^{-1},&n\ \text{odd},\\
 (1+\ind_{5\mid m})/(16m^3),&n=2m,\ (m,6)=1,\\
 0,&4\mid n\ \text{or}\ 6\mid n .
 \end{cases}
\]
At \(n=2,3\) the kernels for \(\Omega_n\) are trivial, so \([Q_2:\Q]=\varphi(2)2^3=8\) and \([Q_3:\Q]=\varphi(3)3^3=54\). The joint densities \(b_U^\Q(n)\) for \(n=1,2,3\) are \(1/2,1/16,1/108\), respectively. Their first-moment weights \(\varphi(n)\) are \(1,1,2\), giving \(1/2+1/16+2/108=251/432\).

For the full first moment there is just one nonidentity class, with \(d/f=1\). Thus \(c_K^\sharp(\Gamma)=\sum_{n\ge1}\varphi(n)b_U^\Q(n)\). Separating the odd levels from \(n=2m\) in the case formula gives
\[
 c_K^\sharp(\Gamma)=\frac12\sum_{n\ {\rm odd}}\frac1{n^3}
   +\frac1{16}\left(\sum_{(m,6)=1}\frac1{m^3}
            +\sum_{\substack{(m,6)=1\\5\mid m}}\frac1{m^3}\right).
\]
All three sums converge absolutely by comparison with \(\zeta(3)=\sum_{n\ge1}n^{-3}\). The sum over odd \(n\) equals \((1-2^{-3})\zeta(3)\) after subtracting the even terms. Inclusion--exclusion for multiples of \(2\) and \(3\) gives
\[
 \sum_{(m,6)=1}\frac1{m^3}
 =(1-2^{-3}-3^{-3}+6^{-3})\zeta(3)
 =(1-2^{-3})(1-3^{-3})\zeta(3).
\]
The last sum counts the extra copy of every term with \(5\mid m\). Writing \(m=5k\) preserves coprimality with \(6\), so
\[
 \sum_{\substack{(m,6)=1\\5\mid m}}\frac1{m^3}
 =5^{-3}\sum_{(k,6)=1}\frac1{k^3}.
\]
The two even-level sums therefore carry the factor \(1+5^{-3}\). Combining them with the odd levels gives
\begin{align*}
 c_K^\sharp(\Gamma)
 &=\left[\frac{1-2^{-3}}2+
   \frac{(1-2^{-3})(1-3^{-3})(1+5^{-3})}{16}\right]\zeta(3)\\
 &=\left(\frac7{16}+\frac{637}{12000}\right)\zeta(3)
 =\frac{5887}{12000}\zeta(3).
\end{align*}

For the second moment, Theorem~\ref{thm:refined-tail} gives the prefactor \(d/(1+(f-1)s)=2/3\). The respective weights at \(n=1,2,3\) are \(J_2(1)=1\), \(J_2(2)=2^2-1=3\) and \(J_2(3)=3^2-1=8\). Thus these three levels give \(\tfrac23(1/2+3/16+8/108)=329/648\). To sum all levels, put
\[
 \psi_{\mathrm D}(n)=n\prod_{\ell\mid n}(1+\ell^{-1}),\qquad
 Z_\psi=\sum_{n\ge1}\frac{\psi_{\mathrm D}(n)}{n^3},
\]
where \(\psi_{\mathrm D}\) is the Dedekind psi function and the product is over primes. Dividing the prime products for \(J_2(n)\) and \(\varphi(n)\) gives \(J_2(n)/\varphi(n)=n\prod_{\ell\mid n}\frac{1-\ell^{-2}}{1-\ell^{-1}}=\psi_{\mathrm D}(n)\). For odd \(m\), the new factor at \(2\) gives \(\psi_{\mathrm D}(2m)=2(1+1/2)\psi_{\mathrm D}(m)=3\psi_{\mathrm D}(m)\). The case formula for \(\varphi(n)b_U^\Q(n)\) therefore yields
\[
 \sum_{n\ge1}J_2(n)b_U^\Q(n)
 =\frac12\sum_{n\ {\rm odd}}\frac{\psi_{\mathrm D}(n)}{n^3}
 +\frac3{16}\sum_{(m,6)=1}(1+\ind_{5\mid m})
                      \frac{\psi_{\mathrm D}(m)}{m^3}.
\]
The Euler factor of \(Z_\psi\) at \(\ell\) is
\[
 Z_{\psi,\ell}
 =1+(1+\ell^{-1})\sum_{k\ge1}\ell^{-2k}
 =\frac{1+\ell^{-3}}{1-\ell^{-2}} .
\]
Since \(Z_{\psi,\ell}-1=O(\ell^{-2})\), the product converges absolutely. Substituting \(1+\ell^{-3}=(1-\ell^{-6})/(1-\ell^{-3})\) gives \(Z_\psi=\zeta(2)\zeta(3)/\zeta(6)\). The factors at \(2,3,5\) are respectively \(3/2,7/6,21/20\). Restricting to \((m,6)=1\) removes the Euler factors at \(2\) and \(3\). Among these terms, those divisible by \(5\) are obtained by subtracting the sum with the factor at \(5\) removed as well. Hence
\[
 \sum_{\substack{(m,6)=1\\5\mid m}}\frac{\psi_{\mathrm D}(m)}{m^3}
 =\frac{Z_\psi}{Z_{\psi,2}Z_{\psi,3}}
   -\frac{Z_\psi}{Z_{\psi,2}Z_{\psi,3}Z_{\psi,5}}
 =\frac{Z_\psi}{Z_{\psi,2}Z_{\psi,3}}\left(1-Z_{\psi,5}^{-1}\right).
\]
The indicator adds this amount to the unrestricted sum over \((m,6)=1\), giving the multiplier \(2-Z_{\psi,5}^{-1}=22/21\). The odd levels contribute \(Z_\psi/(2Z_{\psi,2})\). Combining both parts yields
\begin{align*}
 \frac23 \sum_{n\ge1}J_2(n)b_U^\Q(n)
 &=\frac23 Z_\psi\left(\frac{1}{2Z_{\psi,2}}
       +\frac{3(2-Z_{\psi,5}^{-1})}{16 Z_{\psi,2}Z_{\psi,3}}\right)\\
 &=\frac23 Z_\psi\left(\frac13+\frac{11}{98}\right)
 =\frac{131}{441}\frac{\zeta(2)\zeta(3)}{\zeta(6)} .
\end{align*}
Here the even coefficient is \((3/16)(22/21)/((3/2)(7/6))=11/98\). Finally, \(\zeta(2)=\pi^2/6\) and \(\zeta(6)=\pi^6/945\) give \(\zeta(2)/\zeta(6)=945/(6\pi^4)\), and \((131/441)(945/6)=655/14\). Both exact coefficients evaluate the series in a lower bound. Equality with an empirical limiting moment would also require an upper bound for the contribution of large rational indices.
\end{proof}

For a finite comparison, at a good inert prime \(p\) the cyclic subgroup of \(\F_p^\times\) generated by \(2,3,5\) has order \(\operatorname{lcm}(\ord_p(2),\ord_p(3),\ord_p(5))\), where \(\ord_p(a)\) is the multiplicative order modulo \(p\). Dividing \(p-1\) by this least common multiple gives \(I_p^\Q\). At \(X=10^{14}\), the \(332397\) good inert primes are exactly the \(p\le10^7\) with \(p\equiv3\bmod4\) and \(p\ne3\). On this set the finite sums are
\[
 \sum_p I_p^\Q=391823,\qquad
 \sum_p (p+1)I_p^\Q=1\,888\,920\,079\,192 .
\]
Dividing the first by \(332397\) gives the unweighted mean \(1.17878019\ldots\). The second is the inert contribution to \(S_1(X)\) by the local index identity. Dividing it by \(\Li(10^{14})\) gives \(0.58937729\) to eight decimal places.

\subsection{A splitting criterion for the Gaussian norm-one group}\label{sec:norm-one}
We now prove the refined bounds announced for the field-generating
norm-one group in Section~\ref{sec:gaussian-examples}. Its generators
are not rational, so the joint-density formula of
Lemma~\ref{lem:refined-density} does not apply to this group.
Proposition~\ref{prop:norm-tail} will supply a new Frobenius criterion
for the index inside the norm kernel. Lemma~\ref{lem:refined-weights}
then converts its density into the required moment bounds.
Let \(K=\Q(i)\subset\C\), and let
\(\Gamma\subset K^\times\) be a fixed finitely generated group of
rank \(r>1\) with \(\gamma\bar\gamma=1\) for every
\(\gamma\in\Gamma\). The division fields \(K_n\) and the unrestricted
model moment \(M_1\) now refer to this group over \(K\).
At a good inert prime \(p\), write
\[
 T_p=\{x\in\F_{p^2}^\times:x^{p+1}=1\},\quad
 j_p=[T_p:\Gamma_{(p)}],\qquad I_{(p)}=(p-1)j_p .
\]
The group \(T_p\) is the kernel of the finite-field norm to
\(\F_p^\times\), cyclic of order \(p+1\). For \(n\ge1\), write
\(T_p^n=\{x^n:x\in T_p\}\) for its subgroup of \(n\)-th powers.
Complex conjugation in \(\C\) is denoted by \(c\). The next result
identifies divisibility of \(j_p\) with a Frobenius condition in
\(K_n/\Q\), allowing the positive divisor truncation to retain this
additional local index.

\begin{proposition}[Norm-one coefficient]\label{prop:norm-tail}
Fix \(n\ge1\). The extension \(K_n/\Q\) is Galois, and complex conjugation \(c\) is central in its Galois group. For every good inert rational prime \(p\nmid n\) unramified in \(K_n\),
\[
  n\mid j_p \quad\Longleftrightarrow\quad \Frob_{p,K_n/\Q}=\{c\}.
\]
The density among all rational primes of good inert primes with \(n\mid j_p\) is \(1/[K_n:\Q]\). Consequently for every fixed \(T\ge1\) the contribution of the inert ideals with \(I_{(p)}>T\) to \(S_1(X)/\pi_K(X)\) has lower limit at least
\[
 \sum_{n\ge1}\frac{\varphi(n)}{[K_n:\Q]}=\frac{M_1}{2}.
\]
The lower limit of the full mean is at least \(3M_1/2\).
With \(V_1\) as defined in Theorem~\ref{thm:obstruction},
\(\liminf_{X\to\infty} V_1(X,\nu)\ge M_1/2\) for every
nonnegative measure \(\nu\) of finite first moment. For the three
Gaussian generators in Section~\ref{sec:gaussian-examples},
\(M_1/2\ge251/432\), and the second-moment lower bound is
\(\liminf_{X\to\infty}(\log X)S_2(X)/X^{3/2}\ge329/648\).
\end{proposition}

\begin{proof}
If \(\beta^n=\gamma\in\Gamma\), then
\(|\beta|^n=|\gamma|=1\). A \(\Q\)-embedding of \(K_n\) restricts to
the identity or conjugation on \(K\), so it sends \(\beta\) to some
\(\xi\beta\) or \(\xi\beta^{-1}\), with \(\xi\in\mu_n\). These
elements all belong to \(K_n\), as do the conjugates of \(i\) and of
\(\mu_n\). Thus the finite separable extension \(K_n/\Q\) is normal.
For \(\sigma\in\Gal(K_n/\Q)\) the same description gives
\(|\sigma(\beta)|=1\), whence
\[
 c\sigma(\beta)=\overline{\sigma(\beta)}
 =\sigma(\beta)^{-1}=\sigma(\beta^{-1})=\sigma c(\beta).
\]
The same identity holds on roots of unity, and the two restrictions commute on \(K\), whose Galois group has order two. They therefore commute on the field generated by these elements. This proves that \(\{c\}\) is a conjugacy class.

Omit the finitely many primes of bad reduction, primes ramified in \(K_n/\Q\), and primes dividing \(n\). At an inert prime choose an upper prime of \(K_n\), and write \(\phi\) for its arithmetic Frobenius over \(p\). If \(u_p\) generates the cyclic group \(T_p\) of order \(p+1\), then \(\Gamma_{(p)}=\langle u_p^{j_p}\rangle\) and \(j_p\mid p+1\). When \(n\mid p+1\), the containment in \(T_p^n=\langle u_p^n\rangle\) is equivalent to \(j_p\equiv nk\bmod (p+1)\) for some integer \(k\), or equivalently to \(n\mid j_p\). Hence
\[
 n\mid j_p
 \quad\Longleftrightarrow\quad n\mid p+1\ \text{and}\ 
                \Gamma_{(p)}\subset T_p^{\,n}.
\]
Suppose \(n\mid j_p\). As \(n\mid p+1\), all \(n\) distinct \(n\)-th roots of unity lie in \(T_p\) after reduction. Each reduced generator has one \(n\)-th root in \(T_p\) by the power condition, and all its other roots differ by these roots of unity. Thus the residue \(x\) of each generator root satisfies \(x^p=x^{-1}\). Inertness gives \(\phi(\gamma)=\bar\gamma=\gamma^{-1}\), so \(\phi(\beta)\) and \(\beta^{-1}\) are roots of the same polynomial \(Z^n-\gamma^{-1}\) and have the same residue. Its reduction is separable because \(p\nmid n\) and \(\gamma\) is a unit. Hence \(\phi(\beta)=\beta^{-1}\). The same reasoning for roots of unity gives \(\phi=c\) on the field generators.

Conversely, if \(\phi=c\), it restricts to the nonidentity automorphism of \(K\), so \(p\) is inert. The residues of the roots and roots of unity satisfy \(x^p=x^{-1}\). Thus \(x^{p^2}=x\), which puts them in \(\F_{p^2}\), and \(x^{p+1}=1\) puts them in \(T_p\). The \(n\) distinct reduced roots of unity give \(n\mid |T_p|=p+1\), and the roots of the generators give \(\Gamma_{(p)}\subset T_p^n\). This proves the converse. Chebotarev applied to the singleton class \(\{c\}\) now gives density \(1/[K_n:\Q]\) among all rational primes.

Truncate \(j_p=\sum_{n\mid j_p}\varphi(n)\) at \(n\le n_{\max}\). After discarding \(p\le T+1\), multiply by \(p-1\), so every term comes from an ideal with \(I_{(p)}>T\). For a fixed \(n\), the density just proved and Lemma~\ref{lem:refined-weights} with \(\beta=1\) give
\[
 \sum_{\substack{p\le Y\ {\rm good\ inert}\\n\mid j_p}}(p-1)
 =\left(\frac{1}{2[K_n:\Q]}+o(1)\right)\frac{Y^2}{\log Y}
 =\left(\frac{1}{[K_n:\Q]}+o(1)\right)\frac{X}{\log X},
 \qquad Y=\sqrt X .
\]
The subtraction of one per prime costs \(O(Y)\), and deleting the fixed initial segment costs \(O_T(1)\). Sum the finite truncation, divide by \(\pi_K(X)\), then let \(n_{\max}\to\infty\). Since \([K_n:\Q]=2[K_n:K]\) and \(b(n)=1/[K_n:K]\), the resulting coefficient is
\[
 \sum_{n\ge1}\frac{\varphi(n)}{[K_n:\Q]}
 =\frac12\sum_{n\ge1}\varphi(n)b(n)=\frac{M_1}{2}.
\]
The last equality is the convergent model-moment identity in Corollary~\ref{cor:mom} with \(s=1<r\). The degree-one estimate in Section~\ref{sec:moment-floor} applies to this group over \(K\). Adding its lower bound \(M_1\) to the disjoint inert bound \(M_1/2\) gives \(3M_1/2\). The assertion for \(V_1\) follows by subtracting the first-moment tail of \(\nu\) and sending \(T\to\infty\).

For the explicit generators \(g_j=\varpi_j^2/q_j\), where \(q_j=5,13,17\), one square root is \(\varpi_j/\sqrt{q_j}\). Adjoining the three roots to \(K\) is therefore equivalent to adjoining \(\sqrt5,\sqrt{13},\sqrt{17}\). A product \(5^{e_1}13^{e_2}17^{e_3}\) can be a rational square only if all three exponents are even, by their respective valuations. Kummer theory at \(n=2\) gives \([\Q(\sqrt5,\sqrt{13},\sqrt{17}):\Q]=2^3\). This field is real and \(\Q(i)\cap\mathbb R=\Q\), so \([K_2:\Q]=2\cdot2^3=16\).

At level three the base \(K(\mu_3)=\Q(\mu_{12})\) has degree \(\varphi(12)=4\) and is unramified over \(5,13,17\). At a prime of this base above \((\varpi_j)\), the valuation of \(\prod_k g_k^{e_k}\) is \(e_j\), because the ramification index is one and \(v_{(\varpi_j)}(g_k)=\delta_{jk}\). If the product is a cube then \(3\mid e_j\) for each \(j\). The radical classes thus generate a group of order \(3^3\), giving \([K_3:\Q]=4\cdot3^3=108\) by Kummer theory \cite[v5.10, Theorem~5.30]{MilneFT}.

Since \([K_1:\Q]=2\), the densities at \(n=1,2,3\) are \(1/2,1/16,1/108\). Weighting by \(1,1,2\) gives \(1/2+1/16+2/108=251/432\). At order two, use \(j_p^2=\sum_{n\mid j_p}J_2(n)\) and \(I_{(p)}^2=(p-1)^2j_p^2\). For each of these three levels the cost of replacing \((p-1)^2\) by \(p^2\) is at most \(2Y\pi(Y)=O(Y^2)=o(Y^3/\log Y)\). Lemma~\ref{lem:refined-weights} with \(\beta=2\) weights the level density by \(1/3\), and \(Y^3/\log Y=2X^{3/2}/\log X\). Thus the three Jordan weights \(1,3,8\) give the lower coefficient \(\frac23(1/2+3/16+8/108)=329/648\), already for the inert sum.

\end{proof}

An asymptotic below weight one requires an additional mean-value
hypothesis on \(j_p\). For \(0<s<1\), suppose
\(\sum_{p\le y}^{\rm in} j_p^s=(b+o(1))y/\log y\) with \(b>0\),
where the sum is over good inert rational primes.
Lemma~\ref{lem:refined-weights} with \(\beta=s\) gives
\((b/(1+s)+o(1))Y^{1+s}/\log Y\) for the sum with weight
\(p^s j_p^s\). Since \((p-1)^s/p^s\to1\) and the summands are
nonnegative, the same asymptotic holds with \(p-1\) in place of
\(p\). With \(Y=\sqrt X\) this gives the conditional formula
\[
 \frac{1}{\pi_K(X)}\sum_{p\le\sqrt X}^{\rm in} I_{(p)}^s
 =\left(\frac{2b}{1+s}+o(1)\right)X^{-(1-s)/2},
\]
where the factor two comes from \(\log Y=(\log X)/2\).

\paragraph{Generators in a proper subfield.}
The subfield mechanism in Section~\ref{sec:gaussian-examples} also
extends to a tower of number fields \(K/K_0/\Q\) without a normality
assumption. Let \(\Gamma\subset K_0^\times\) be fixed and finitely
generated of positive rank. Consider a rational prime \(p\) unramified
in \(K\) and good for \(\Gamma\) at every prime above it, with
ideals \(\p\mid\mathfrak q\mid p\) in \(K,K_0,\Q\), respectively.
Let \(k_\mathfrak q=\mathcal O_{K_0}/\mathfrak q\), and write
\(I_\mathfrak q=[k_\mathfrak q^\times:
\operatorname{red}_\mathfrak q(\Gamma)]\) for the residual index
over \(K_0\). Write \(f=\deg(\p)\) and
\(e=\deg(\mathfrak q)\) for their absolute residue degrees.
Then \(k_\mathfrak q\hookrightarrow k_\p\) gives
\(f=e[k_\p:k_\mathfrak q]\). Reduction at \(\p\) factors through
this injection, so the two images of \(\Gamma\) have the same order.
By \eqref{eq:index},
\[
 I_{\p}=\frac{p^f-1}{p^e-1}\,I_{\mathfrak q}.
\]
If \(K_0\subsetneq K\), a set of rational primes of positive density
realizes \(e=1\) and a fixed \(f>1\). To see this, let
\(\widetilde K\) be a Galois closure of \(K/\Q\), and put
\[
 G_{\mathrm{cl}}=\Gal(\widetilde K/\Q),\qquad
 H=\Gal(\widetilde K/K)\subsetneq
 H_0=\Gal(\widetilde K/K_0).
\]
Choose \(g\in H_0\setminus H\). Chebotarev gives positive density
for its conjugacy class, and deleting the finitely many bad primes
preserves this density. For each remaining unramified prime in that
class, choose a prime \(\mathfrak R\) of \(\widetilde K\) with
Frobenius exactly \(g\), and let \(\p,\mathfrak q\) be its
restrictions. The decomposition group at \(\mathfrak R\) over \(\Q\)
is \(\langle g\rangle\). Over \(K\) and \(K_0\) its subgroups are
\(\langle g\rangle\cap H\) and
\(\langle g\rangle\cap H_0\), respectively. Unramifiedness makes
their orders equal to the corresponding residue degrees
\cite[Ch.~8]{MilneANT}. By the tower formula for residue fields,
\[
 [k_\p:\F_p]=\frac{|\langle g\rangle|}{|\langle g\rangle\cap H|}=f>1,\qquad
 [k_\mathfrak q:\F_p]=\frac{|\langle g\rangle|}{|\langle g\rangle\cap H_0|}=1.
\]
The strict inequality follows from \(g\notin H\), and the second equality from \(g\in H_0\). Each such rational \(p\) therefore supplies at least one ideal of norm \(p^f\) with \(I_\p\ge(p^f-1)/(p-1)\ge p^{f-1}\). Counting those \(p\) in \(X^{1/f}/2<p\le X^{1/f}\) gives the exponent \(a_f(s)\) of \eqref{eq:resdeglower}. The all-class coefficient \(c_K^\sharp\) above is stated for rational generators and Galois \(K/\Q\).

\section{Admissible ranks and the weight-one obstruction}\label{sec:range}
Theorem~\ref{thm:law} gives a convergence range in terms of
\(r,\theta\) and \(\sigma\), while Section~\ref{sec:obstruction}
exhibits arithmetic obstructions at larger weights. We now turn the
parameter range into a criterion for the least rank needed at a
prescribed weight, illustrate the effect of different common zero
bounds, and distinguish the limit of the estimate from the obstruction
at weight one.

\subsection{The rank required for a prescribed weight}\label{sec:rank-threshold}
Dividing the two fractions in \eqref{eq:parameters} gives
\begin{equation}
 \sigma_*=\frac{r(1-\theta)-\theta}{r(1-\theta)+1}
          =1-\frac{1+\theta}{r(1-\theta)+1}.
 \label{eq:weight-ceiling}
\end{equation}
Fix \(1/2\le\theta<1\) and \(0\le\sigma<1\). The saving in
\eqref{eq:law}, before its arbitrarily small loss, is
\[
 \dd-u\sigma
 =\frac{r(1-\theta)(1-\sigma)-\theta-\sigma}{2r+1}.
\]
It is positive exactly when
\(r(1-\theta)(1-\sigma)>\theta+\sigma\), which also implies
\(\theta<r/(r+1)\). Thus, assuming \(\mathcal Z(\theta)\), the
least rank for which Theorem~\ref{thm:law} gives a power saving at
weight \(\sigma\) is
\begin{equation}
 r_{\min}(\theta,\sigma)=
 1+\left\lfloor\frac{\theta+\sigma}{(1-\theta)(1-\sigma)}\right\rfloor .
 \label{eq:min-rank}
\end{equation}
The strict inequality excludes the endpoint. Under GRH the condition
becomes \(r>(1+2\sigma)/(1-\sigma)\), equivalently
\(\sigma<(r-1)/(r+2)\). At zero weight it is
\(r>\theta/(1-\theta)\). For a single prescribed index over \(\Q\)
without an additional filter, Pappalardi and Susa
\cite[p.~322]{PappalardiSusa2013} had identified the corresponding
threshold \(\theta<r/(r+1)\). Here \eqref{eq:min-rank} applies to
the full weighted norm.

In rank one the hypotheses would require
\(1/2\le\theta<1/2\). Substituting \(r=1,\theta=1/2\) in the
balance gives \(\dd=0\) even at zero weight. This is a limitation of
the present power-saving estimate. The logarithmic distribution
estimate of Moree, Perucca and Sgobba includes torsion-free groups of rank one
\cite[Theorem~1]{MoreePeruccaSgobba2024}, and Hooley's theorem gives
the primitive-root density for an admissible fixed rational integer
under its own GRH hypotheses \cite{Hooley1967}. A power-saving
estimate for all sets of indices of a single rational generator
requires an additional input.

\subsection{Illustrations with common zero bounds}\label{sec:zero-inputs}
At \(\sigma=0\), the rank criterion gives the following values.
The last two rows take the statements of the cited preprints as
additional hypotheses. In the third row, \(\theta_{\rm Liu}\)
denotes the bound called \(\theta_G\) in that source.
\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Common upper bound & Least rank & Source of the input\\
\midrule
\(1/2\) & \(2\) & GRH for all composita \(E_n\)\\
\(7/8\) & \(8\) & Hu, v2, Theorem~1.2 \cite{Hu2026}\\
\(\theta_{\rm Liu}\approx0.87333\) & \(7\) & Liu, v1, Theorem~7.33 \cite{Liu2026}\\
\bottomrule
\end{tabular}
\end{center}
Both cited statements cover the trivial unitary Hecke character of
every number field. Its \(L\)-function over \(E_n\) is
\(\zeta_{E_n}\), so a boundary common to all number fields would
supply \(\mathcal Z(\theta)\) for every level \(n\). These are
illustrations of the family hypothesis in Theorem~\ref{thm:law}; we
use the preprints as stated, without an independent verification of
their analytic proofs.

For \(r=8\) and \(\theta=7/8\), \eqref{eq:parameters} gives
\(u=2/17\), \(\dd=1/136\) and \(\sigma_*=1/16\). For the Liu
input, the stated enclosure is
\[
 0.8733326374459049352 < \theta_{\rm Liu} < 0.8733326374459051924.
\]
Substituting this enclosure into \eqref{eq:min-rank} gives
\(r_{\min}(\theta_{\rm Liu},0)=7\). At \(r=7\),
\[
 u=\frac{8-7\theta}{15},\qquad
 \dd=\frac{7-8\theta}{15},\qquad
 \sigma_*=\frac{7-8\theta}{8-7\theta}.
\]
At \(\theta=\theta_{\rm Liu}\), these are approximately
\(0.12577810\), \(0.00088926\) and \(0.00707007\), respectively.
Thus this least rank permits a positive but narrow weight range;
the rank criterion alone does not describe the size of the saving.

\subsection{The method's ceiling and the arithmetic obstruction}\label{sec:weight-obstruction}
For every fixed \(\theta<1\), \eqref{eq:weight-ceiling} gives
\(\sigma_*\to1\) as \(r\to\infty\). Nevertheless, the estimate
cannot be extended to weight one uniformly over the groups and fields
in the theorem. For any \(r\ge2\), take \(r\) distinct rational
primes as generators in \(K=\Q(i)\) and use the unrestricted count.
Their valuations give rank \(r\), and \eqref{eq:momentconstant}
gives a finite first moment for \(D\). Theorem~\ref{thm:obstruction}
and Corollary~\ref{cor:gauss-refined}, with \(\nu=D\), give
\[
 \liminf_{X\to\infty}\sum_{t\ge1}t|P_X(t)-D(t)|
 \ge\frac{(1-2^{-r})\zeta(r)}2>\frac12.
\]
With weight \(t^\sigma\), the discrepancy tends to \(+\infty\)
for every \(\sigma>1\).
This is an arithmetic obstruction supplied by higher-degree ideals.

The earlier ceiling \(\sigma_*\) comes from the balance
\eqref{eq:balance} between the single-level error and
Lemma~\ref{lem:tail}, whose exponent is
\(\kappa_r=1+1/r\). The argument does not decide the interval
\(\sigma_*\le\sigma<1\). For \(K=\Q\), every prime ideal has
degree one, so the higher-degree mechanism is absent.
Sections~\ref{sec:refined} and~\ref{sec:norm-one} describe the
classwise scales below one and the additional moment hypotheses
needed for asymptotics. The parameter ceiling and the weight-one
obstruction therefore mark different limits: the former belongs to
the estimate, while the latter prevents a general convergence theorem
at the first moment.

\section{Conclusions}\label{sec:conclusions}
The two main results distinguish quantitative control of a fixed group's
index distribution from control of its positive moments. We obtain a
power saving for the full weighted distribution and unconditional
counterexamples to the all-prime-ideal formulation of Ambrose's moment
heuristic. Under GRH, the Gaussian examples have convergent index
distributions while their normalized means remain separated from the
finite model first moment.

The quantitative advance over the distribution theorem of Moree,
Perucca and Sgobba \cite[Theorem~1]{MoreePeruccaSgobba2024} is the
combination of a power-saving rate and positive power weights. Their
uniform estimate for arbitrary sets of indices gives an unweighted
normalized error \(O((\log X)^{-r/(r+1)})\). Under GRH,
Theorem~\ref{thm:law} gives
\[
 \sum_{t\ge1}t^\sigma|P_{X,C}(t)-D_C(t)|
 \ll_{K,F,\Gamma,\sigma,\eps}
 X^{-\frac{r-1-(r+2)\sigma}{2(2r+1)}+\eps},
 \qquad r\ge2,\quad 0\le\sigma<\frac{r-1}{r+2}.
\]
Section~\ref{sec:range} makes this range explicit as the least-rank
criterion \eqref{eq:min-rank}; under GRH it is
\(r>(1+2\sigma)/(1-\sigma)\).
For example, at rank three and zero weight the respective rates are
\(O((\log X)^{-3/4})\) and \(O(X^{-1/7+\eps})\); the new estimate
also controls positive weights below \(2/5\). It is uniform in the
Frobenius filter and permits torsion. The earlier theorem includes
rank one, which remains outside our power-saving range.

The algebraic coefficients agree with the earlier model for torsion-free
groups. The common-half-plane threshold \(\theta<r/(r+1)\) and the
cutoff by divisor size also have rational precedents
\cite{FelixThesis2011,PappalardiSusa2013}. The additional conclusion
here is control of the sum of all absolute errors with an increasing
power weight, over a general number field. Corollary~\ref{cor:mom}
turns this estimate into convergent empirical moments with explicit
Jordan-series constants. The model moments are finite unconditionally
for \(0<s<r\); empirical convergence is established in the smaller
conditional range \(0<s<\sigma_*\).

The unconditional result rules out several of the proposed moment scales.
For rational generators of rank \(r>1\) in a nontrivial finite Galois
extension of \(\Q\), each occurring residue degree \(f>1\) gives
\[
 S_s(X)\gg\frac{X^{a_f(s)}}{\log X},\qquad
 a_f(s)=\frac{1+(f-1)s}{f}.
\]
Comparison with the three proposed scales disproves Ambrose's heuristic
\cite[\S4.2, (4.2)]{AmbroseThesis2014} throughout
\(1<s<1+f(r-1)\), when prime ideals of every residue degree are
counted. In both Gaussian rank-three examples this interval is
\(1<s<5\). This concerns fixed groups; Ambrose's theorems on averages
over generating tuples \cite{Ambrose2014} have different quantifiers.

At weight one the conclusion concerns the coefficient of the mean.
Section~\ref{sec:moment-floor} proves, for any fixed group of rank
greater than one over any number field, that the degree-one part has
normalized lower limit at least \(M_1\). Under the rational-generator
hypotheses above, Theorem~\ref{thm:refined-tail} adds the disjoint
higher-degree contribution and gives
\[
 \liminf_{X\to\infty}\frac{S_1(X)}{\pi_K(X)}
 \ge M_1+c_K^\sharp(\Gamma)>M_1.
\]
The constant \(c_K^\sharp(\Gamma)\) is finite for \(r>1\) and
infinite for \(r=1\). More generally, Theorem~\ref{thm:refined-tail}
gives an explicit Jordan-series lower coefficient in each Frobenius
class for every positive moment order. This retains the joint
dependence of the rational index and Frobenius through the coefficients
\(b_U^\Q(n)\). Thus a finite model moment does not force convergence
of the empirical mean to that moment. The scale \(\Li(X)\) at
\(s=1<r\) is not excluded by this lower bound.

The explicit coefficients quantify the effect. For
\(\Gamma=\langle2,3,5\rangle\) over \(\Q(i)\),
Corollary~\ref{cor:gauss-refined} evaluates the first-moment lower-bound
constant as \((5887/12000)\zeta(3)\). Its second-moment coefficient is
\(655\zeta(3)/(14\pi^4)=0.577349508443\ldots\) at the scale
\(X^{3/2}/\log X\). These are exact values of coefficients in proved
lower bounds. Proposition~\ref{prop:norm-tail} supplies a separate
Frobenius criterion for the explicit norm-one group that generates \(\Q(i)\)
as a field. The density \(1/[K_n:\Q]\) gives an inert mean
contribution of at least \(M_1/2\ge251/432\), a full-mean lower
limit of at least \(3M_1/2\), and a second-moment coefficient at least
\(329/648\). The final argument of Section~\ref{sec:norm-one} also
extends the growth mechanism to generators in a proper subfield,
without requiring \(K/\Q\) to be Galois.

The weight ceiling \(\sigma_*\) belongs to the present large-index
estimate. The obstruction at weight one is arithmetic: in these
examples it prevents convergence in first-moment weighted variation,
and the discrepancy diverges at every larger weight against any
nonnegative measure of finite first moment. The interval
\(\sigma_*\le\sigma<1\), power-saving rates at rank one, and
classwise asymptotics beyond the conditional moment range require
further large-index control. Improving that control could enlarge the
convergence range, but cannot remove the first-moment defect proved here.

\begin{samepage}
\section*{Use of artificial intelligence}
The author directed the investigation, selected the questions and requested revisions and detailed
checks of the arguments. OpenAI ChatGPT and Codex were used extensively for mathematical
exploration, the development and checking of arguments, drafting and revising the manuscript,
checking references, and preparing computational checks. The author used Anthropic’s Claude
for several rounds of independent review of the arguments and computations.
\par
\end{samepage}
\bibliographystyle{unsrt}
{\small\setlength{\bibsep}{2pt plus .4pt minus .2pt}\raggedright\bibliography{references}}
\end{document}